%% file: main.tex
\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Sharp critical dimensions of string residues},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 81T30, 33C45, 41A60, 81U05},
  pdfkeywords={string amplitudes, partial-wave unitarity, Gegenbauer polynomials, critical dimension, heterotic string}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\input{numbers.gen.tex}

\title[Sharp critical dimensions of string residues]{Sharp critical dimensions of string residues}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 25, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $6$ of $6$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, and \url{https://mathdiscoveries.org/results/sharp-critical-dimensions-of-string-residues}. The statement audit is an automated check only.}

\begin{document}

\begin{abstract}
In a unitary theory the residues of elastic scalar tree amplitudes at physical massive poles expand in spherical harmonics with nonnegative coefficients. We test Gegenbauer coefficients in real dimension $D>3$ at level $n$. The heterotic polarization factors are proportional to $1$ and $x^2+3$ ($x$ the scattering cosine). We prove that at every large level all allowed coefficients are strictly positive exactly for $D$ below the first zero of the lowest-spin one. As $n\to\infty$ this zero is $2k(\log n+\gamma)+2+2(\zeta(2)+\zeta(3))/\log n+O(1/\log^2n)$. Here $\gamma$ is Euler's constant and $k=1$ for the open superstring, $2$ for both heterotic residues. Thus for each $D>3$ only finitely many levels fail, and the last grows like $e^{(D-2)/(2k)-\gamma}$. The onset is uncomputed. Exact checks confirm this pattern for $3\le n\le40$, in the heterotic case for $3\le n\le20$. Companion page and archive: \url{https://mathdiscoveries.org/results/sharp-critical-dimensions-of-string-residues}.
\end{abstract}

\maketitle

\section{The question and the answer}\label{sec:intro}
We call a massive pole of a four-particle tree amplitude physical if its mass exceeds the total mass of each pair of external states. For massless external states every massive pole is physical. In a unitary theory the residue at a physical pole is, for each spin, a positive semidefinite matrix whose rows and columns are the pairs of external states. The diagonal entries belong to elastic scattering, and they are sums of squared absolute values of couplings. So for elastic scattering of scalars the residue at a physical pole expands in spherical harmonics with nonnegative coefficients, one for each spin. In $D$ spacetime dimensions these are the harmonics on the sphere $S^{D-2}$ of directions in the $D-1$ spatial dimensions. For three string residue polynomials we locate the first spin to fail as $D$ increases at fixed large $n$.

\paragraph{The residues.}
Let $n\ge1$ be an integer and let $x=\cos\theta$, where $\theta$ is the scattering angle. Put
\[
 t=\frac{n(x-1)}2,\qquad u=-\frac{n(x+1)}2,\qquad t+u=-n .
\]
We study the polynomials in $x$
\begin{equation}\label{eq:defs}
\begin{gathered}
 P_n=\prod_{j=1}^{n-1}(t+j),\qquad S_n=(x^2+3)R_n,\\
 R_n=-\Bigl(\frac{tu}{n+1}+\frac{nu}{t+1}+\frac{nt}{u+1}\Bigr)P_n^2 .
\end{gathered}
\end{equation}
Up to positive factors, $P_n$ comes from one cyclic ordering of the open superstring amplitude with the polarization factor removed. A single ordering need not be a diagonal elastic amplitude, so we draw no unitarity conclusion from $P_n$ alone. For $R_n,S_n$ we use one Cartan current on all four legs and two polarization choices. Section~\ref{sec:origin} motivates~\eqref{eq:defs} from published amplitudes. The proofs use only the polynomials.

\paragraph{The test.}
The dimension $D>3$ is a real number and $\lambda=(D-3)/2$. The Gegenbauer polynomials $C_J=C_J^{(\lambda)}$ are given by $C_0=1$, $C_1=2\lambda x$ and
\begin{equation}\label{eq:rec}
 (J+2)C_{J+2}=2(J+1+\lambda)xC_{J+1}-(J+2\lambda)C_J .
\end{equation}
Every polynomial $f$ has a unique expansion $f=\sum_Jb_J(f;D)C_J$. The number $b_J(f;D)$ is the coefficient of spin $J$. The parity of $f$ decides which spins can occur. We call $J$ \emph{allowed} for $P_n$ if $J\le n-1$ and $J\equiv n-1$ modulo $2$. For $R_n$ the allowed spins are the even $J\le2n$, and for $S_n$ the even $J\le2n+2$. We say that $f_n$, one of these three polynomials, is \emph{positive} in dimension $D$ if $b_J(f_n;D)>0$ for every allowed $J$. Let $e=e(f_n)$ be the lowest allowed spin. It is $0$ or $1$ for $P_n$, and $0$ for $R_n$ and $S_n$. The \emph{critical dimension} is
\[
 D_f(n)=\sup\bigl(\{3\}\cup\{D>3:f_n\text{ is positive in }D\}\bigr)\in[3,\infty] .
\]

\paragraph{What was expected.}
For fixed $D$ and $J$ Arkani-Hamed, Eberhardt, Huang and Mizera~\cite[Section 4.3.1]{aehm} computed the asymptotic series of $b_J(P_n;D)$ in powers of $1/\log n$. Here $n$ runs through the levels at which $J$ is allowed, since at the others the coefficient is zero. There they compare its first two terms and expect from this that the coefficients are positive for $n\gtrsim e^{\gamma(D-2)/2}$ in all dimensions, with finitely many possible exceptions. Here $\gamma=0.577\ldots$ is Euler's constant. They add that they were unable to turn this into a rigorous bound. Numerical work and proofs at $D\le10$ have also suggested that the lowest spins control positivity~\cite{wang,rw,mansfield}. We prove that for every $D$ the exceptions are finite in number, and that for all large $n$ the lowest spin is the first to fail as $D$ grows. The true scale of the last exception is $e^{(D-2)/2-\gamma}$, which is exponentially larger in $D$.

\paragraph{Results.}
Put $k(P)=1$ and $k(R)=k(S)=2$, and write $k=k(f)$. We say that a statement holds for all large $n$ if it holds for all $n\ge n_0$ with some $n_0$. The number $n_0$ is not computed.

\begin{theorem}[The lowest spin fails first]\label{thm:main}
For each of the three families $f\in\{P,R,S\}$ there are real numbers $D_f(n)$ such that for all large $n$ the following holds. We have $D_f(n)>3$, and for real $D>3$ the polynomial $f_n$ is positive in dimension $D$ if and only if $D<D_f(n)$. At $D=D_f(n)$ the coefficient of the lowest allowed spin is zero and every other allowed coefficient is strictly positive. As $n\to\infty$,
\[
 D_f(n)=2k(\log n+\gamma)+2+o(1) .
\]
\end{theorem}

For all large $n$ the numbers $D_f(n)$ in the theorem are the critical dimensions defined above. The next two theorems give the precise form.

\begin{theorem}[The lowest coefficient decides]\label{thm:decides}
There is one $n_0$ for the three families such that for all $n\ge n_0$:
\begin{enumerate}
\item[(a)] $3<D_f(n)\le2k\log n+6$, and for real $D>3$ the polynomial $f_n$ is positive in $D$ if and only if $D<D_f(n)$;
\item[(b)] at $D=D_f(n)$ the coefficient $b_e(f_n;D)$ is zero and all other allowed coefficients are strictly positive;
\item[(c)] $D_f(n)$ is the only zero of $b_e(f_n;D)$ in $3<D\le2k\log n+6$, and $b_e(f_n;D)<0$ for $D_f(n)<D\le2k\log n+6$.
\end{enumerate}
\end{theorem}

We test strict positivity, which is the stronger condition. In a physical elastic scalar channel unitarity allows zero coefficients at the pole but excludes negative ones. The two conditions differ at level three. In $D=10$ all coefficients of $P_3$ are nonnegative, but the one of spin $0$ is zero. For $n\ge n_0$ all allowed coefficients are nonnegative exactly for $3<D\le D_f(n)$, as we show after the proof of the theorem. So the first zero of $b_e(f_n;D)$ is the boundary for both conditions. Part~(c) guarantees that for $3<D\le2k\log n+6$ the sign of $b_e$ alone decides whether they hold. At larger $D$ this test can fail. For example, let $n=4m+1$ with $m\ge1$. Then $P_n=\prod_{j=1}^{2m}\bigl((nx/2)^2-(j-\frac12)^2\bigr)$ has a positive constant term and a negative coefficient of $x^2$. For fixed $J$ the monic multiple of $C_J$ tends coefficientwise to $x^J$ as $D\to\infty$. So if $D$ is large enough for this $n$, the numbers $b_0$ and $b_2$ have the signs of the constant term and of the coefficient of $x^2$, respectively. Hence $b_0>0>b_2$.

\begin{theorem}[The critical dimension]\label{thm:expansion}
For each family, as $n\to\infty$,
\[
D_f(n)=2k(\log n+\gamma)+2 +\frac{2(\zeta(2)+\zeta(3))}{\log n}+O\Bigl(\frac1{(\log n)^2}\Bigr).
\]
\end{theorem}

This supporting corollary substitutes the three values of $k$ in Theorem~\ref{thm:main}.

\begin{corollary}[A factor of two]\label{cor:leading}
As $n\to\infty$ one has $D_P(n)=2\log n+2+2\gamma+o(1)$, while $D_R(n)$ and $D_S(n)$ are both $4\log n+2+4\gamma+o(1)$.
\end{corollary}

We can also fix the dimension and ask for the levels that fail. Let $N_f(D)$ be the least integer $N\ge1$ such that $f_n$ is positive in $D$ for every $n\ge N$, and $N_f(D)=\infty$ if there is none. If $1<N_f(D)<\infty$, the last exceptional level is $N_f(D)-1$. If $N_f(D)=1$, there are no exceptional levels.

\begin{theorem}[First level of the positive tail]\label{thm:level}
For each family $N_f(D)$ is finite for every real $D>3$. As $D\to\infty$ through the real numbers,
\[
\log N_f(D)=\frac{D-2}{2k}-\gamma -\frac{2(\zeta(2)+\zeta(3))}D+O\Bigl(\frac1{D^2}\Bigr).
\]
\end{theorem}

\begin{corollary}[Growth of the exceptional range]\label{cor:equiv}
As $D\to\infty$ the ratios of $N_P(D)$ to $e^{-1-\gamma}e^{D/2}$, and of $N_R(D)$ and $N_S(D)$ to $e^{-1/2-\gamma}e^{D/4}$, tend to $1$.
\end{corollary}

\begin{corollary}[Finitely many exceptions]\label{cor:finite}
For each family and every real $D>3$ there are only finitely many pairs $(n,J)$ with $n\ge1$ and $J$ allowed such that $b_J(f_n;D)\le0$. All of them have $n<N_f(D)$. If $N_f(D)>1$, there is such a pair with $n=N_f(D)-1$.
\end{corollary}

\begin{corollary}[The scale for the superstring]\label{cor:scale}
For all large $D$ the last level at which $P_n$ has an allowed coefficient that is not positive is $N_P(D)-1$, and its ratio to $e^{(D-2)/2-\gamma}$ tends to $1$. There is a constant $c>0$ such that for all large $D$ it is at least $e^{cD}e^{\gamma(D-2)/2}$.
\end{corollary}

For small levels we have an exact computation.

\begin{proposition}[Small levels]\label{prop:small}
Let $3\le n\le40$ for $f=P$, and $3\le n\le20$ for $f=R$ and $f=S$. Then $3<D_f(n)<\infty$. The lowest allowed coefficient of $f_n$ is strictly positive for $3<D<D_f(n)$ and zero at $D=D_f(n)$, where all other allowed coefficients are strictly positive.
\end{proposition}

\begin{proposition}[Level three]\label{prop:three}
$D_P(3)=10$.
\end{proposition}

It is well known that the dimension ten of the superstring is visible at this level~\cite{aehm,mansfield}. By Mansfield's theorem~\cite{mansfield} $D_P(n)\ge10$ for all $n$. At the levels $n=1,2$ all three polynomials are positive in every dimension $D>3$, because $P_1=1$, $P_2=x$, $R_1=(x^2+15)/8$ and $R_2=(x^4+11x^2)/3$, and powers of $x$ have positive coefficients at all allowed spins. Table~\ref{tab:small} lists the critical dimensions up to level twenty.

\paragraph{The mechanism.}
Put $x=1-2s/n$, so that $s=-t$ measures the distance from forward scattering. For bounded $s$ and large $n$ the residue $P_n$ is close to a multiple of $n^{-s}/\Gamma(1-s)$, while $R_n$ and $S_n$ are close to multiples of $n^{-2s}/(\Gamma(1-s)\Gamma(2-s))$. All three are positive for $0<s<1$ and negative for $1<s<2$. The coefficient of spin $J$ is an integral of the residue against $C_J$ and a weight that behaves like $s^{(D-4)/2}$. For the lowest spin the leading power of the weight and the decay give a Gamma density on $s>0$ proportional to $s^{(D-4)/2}n^{-ks}$, with mean $(D-2)/(2k\log n)$. For $D=2k\log n+O(1)$ it concentrates near the sign change at $s=1$. For $P_n$ this predicts $\log n$ near $(D-2)/2$. The shift $-\gamma$ comes from the refined rate in Section~\ref{sec:lowest} and inversion in Section~\ref{sec:proofs}. For large $n$ and $2k\log n\le D\le2k\log n+6$, each allowed spin $e<J\le\sqrt n\log n/20$ contributes an extra factor decreasing in $s$ on $[0,2]$. This favours the positive side enough to keep its coefficient positive when the lowest one vanishes. The factor $2$ between the heterotic string and the superstring is the factor between the decay rates $n^{-2s}$ and $n^{-s}$.

For large $n$ every allowed spin $J>\sqrt n\log n/20$ has positive coefficient throughout $3<D\le2k\log n+6$.

\paragraph{Plan.}
Sections~\ref{sec:low}--\ref{sec:high} treat the spin ranges, combined in Section~\ref{sec:proofs}. Lean proves the theorems, corollaries and propositions but replaces the estimates of Sections~\ref{sec:lowest}--\ref{sec:high} and several of Section~\ref{sec:low} by others (Section~\ref{sec:data}).

\section{Origin of the polynomials}\label{sec:origin}
\paragraph{Superstring.}
We take the amplitudes of this section from the literature. In units with $\alpha'=1$ the tree amplitude of four massless open superstring states in a fixed cyclic order is a polarization factor times $-\Gamma(-s)\Gamma(-t)/\Gamma(1-s-t)$, see~\cite{aehm}. We compute the limits for generic $t$. They are polynomials, and so give the residues for all $t$. As $s\to n$ the first Gamma function is $(-1)^n/(n!\,(n-s))$ up to a bounded term, and
\[
 \frac{\Gamma(-t)}{\Gamma(1-n-t)}=\prod_{j=1}^{n-1}(-t-j)=(-1)^{n-1}P_n .
\]
So $(n-s)$ times the function tends to $P_n/n!$. For the polarizations $\varepsilon,\varepsilon,\bar\varepsilon,\bar\varepsilon$ described below the polarization factor is a positive multiple of $s^2$, which is constant on the pole.

\paragraph{Heterotic string.}
Let $s+t+u=0$ in units with $\alpha'=4$. For four states that carry the same Cartan current the amplitude is a polarization factor times
\[
\mathcal A=\frac{\Gamma(-s)\Gamma(-t)\Gamma(-u)}{\Gamma(1+s)\Gamma(1+t)\Gamma(1+u)} \times\Bigl(\frac{tu}{1+s}+\frac{su}{1+t}+\frac{st}{1+u}\Bigr),
\]
see~\cite{ghmr} for the heterotic string. The function $\mathcal A$ is also the reduced amplitude in~\cite[Eq.\ (2.18)]{bkr}, there written over a common denominator. At $s\to n$ we have $\Gamma(-t)/\Gamma(1+u)\to(-1)^{n-1}P_n$ and $\Gamma(-u)/\Gamma(1+t)\to P_n$. So $(n-s)\mathcal A\to R_n/n!^2$. For every $n\ge1$ this limit, without a polarization factor, is also the value at $N=2$ of the singlet residue in~\cite[Eq.\ (5.13)]{hwwz}, where the gauge group is $\mathrm{SO}(N)$. At $N=2$ this group is abelian, and the uniqueness theorem of~\cite{hwwz} does not cover it. We compare only the formulas.

In both string theories the polarization factor of four gauge bosons is the polynomial $F^4$ of~\cite[Eqs.\ (1.15), (2.1)]{aehm}. In the heterotic string it comes from the superstring side and does not depend on the currents. Let $s$, $t$ and $u$ belong to the pairs $12$, $14$ and $13$ of states. For polarizations orthogonal to the momenta $F^4$ is, by~\cite[Eq.\ (2.3)]{aehm}, a constant multiple of
\[
-st\,(\varepsilon_1\cdot\varepsilon_3)(\varepsilon_2\cdot\varepsilon_4)
 -su\,(\varepsilon_2\cdot\varepsilon_3)(\varepsilon_1\cdot\varepsilon_4) -tu\,(\varepsilon_1\cdot\varepsilon_2)(\varepsilon_3\cdot\varepsilon_4) .
\]
To obtain elastic scalars by dimensional reduction, take noncompact momenta and fixed internal polarizations, conjugated on outgoing legs. The internal polarizations are invariant under all spatial rotations of the scattering problem. Orthogonality at one configuration alone would not suffice. A nonzero complex null polarization needs two real internal directions, a real unit polarization only one. We take the overall sign for which the forward residues of elastic scattering are positive. For $\varepsilon,\varepsilon,\bar\varepsilon,\bar\varepsilon$ with $\varepsilon\cdot\varepsilon=0$ the expression is $s^2|\varepsilon\cdot\bar\varepsilon|^2$, which is constant on the pole. This gives $R_n$. For four equal real polarizations of length one it is $(s^2+t^2+u^2)/2$, which equals $n^2(x^2+3)/4$ at $s=n$. This gives $S_n$.

\section{Earlier work}\label{sec:known}
\paragraph{Fixed spin and dimension.}
The leading term of $b_J(P_n;D)$ for fixed $J$ and $D$, and the series in $1/\log n$, are in~\cite[Section 4.3.1]{aehm}, derived from a double contour formula that as written holds for even $D$. Similar analyses at fixed spin are in~\cite{bdsv} for the Coon amplitude in an expansion around the string amplitude, in~\cite{ms} for a hypergeometric family and in~\cite{bsvw} for amplitudes with other spectra. For allowed $J$ and with $g=1/\Gamma$ the series of~\cite{aehm} is, up to a positive factor, $\sum_{m\ge0}\binom{D/2-2+m}m(-\log n)^{-m}g^{(m)}(1)$. If one sums it formally, one finds the integral of $g(1-s)$ against the Gamma density proportional to $s^{D/2-2}n^{-s}$, which we use in Section~\ref{sec:lowest}. The integral over all $s>0$ diverges, so this is only a formal calculation with moments. In Section~\ref{sec:lowest} we integrate up to $s=2$ and extend only a Taylor polynomial to $s>0$. The formal sum gives the superstring case of Theorem~\ref{thm:expansion}, including the term with $1/\log n$. But the series is derived for fixed $D$, and here $D$ grows with $\log n$. What we add for the superstring is a proof that this is legitimate, uniformly in $D$, together with the control of all spins. The heterotic law, with its factor $2$, is not covered by that series.

\paragraph{Positivity up to dimension ten.}
Mansfield~\cite{mansfield} proves that all coefficients of $P_n$ are nonnegative for $D\le10$, and also treats a heterotic amplitude without colour. For $D\le6$ this was known from~\cite{aehm}. Chen and Yin~\cite{cy} prove that the coefficients for the bosonic open string are nonnegative in the sharp range $D\le26$. They are not all positive in our sense, since the spin-$0$ coefficient of $P_3$ vanishes at $D=10$ and some coefficients for the bosonic string vanish at $D=26$. From Mansfield's theorem it follows in a few lines, as we show at the end of Section~\ref{sec:tools}, that $R_n$ and $S_n$ have nonnegative coefficients at $D=10$ and are positive for $D<10$. For $D=10$ and $n\ge256$ let $G_0=P_n$ and let $G_{r+1}$ be the second central difference of $G_r$ in the variable $t$, with step one. Palacios Vilela~\cite[Lemma 3.1]{pv} states that all $G_r$ and all $5(n+5)G_r-G_{r+1}$ have nonnegative coefficients. For an allowed $J$ put $r=(n-1-J)/2$. Then $G_r$ has degree $J$ and a positive leading coefficient, so its coefficient of spin $J$ is positive. By the lemma so is the one of $P_n$. So $P_n$ is positive in dimension $10$, and by~\eqref{eq:sum} so are $R_n$ and $S_n$, since the coefficients of $A_n$ are nonnegative at $D=10$ by the end of Section~\ref{sec:tools}. So Corollary~\ref{cor:finite} was within reach for $D\le10$. For $D>10$ positivity of $P_n$ fails at least at $n=3$. There we know of no earlier proof that the levels that fail are finite in number. We have not settled whether the method of~\cite{pv} extends to $D>10$. In dimension $4$ positivity results for heterotic amplitudes with general current algebras are in~\cite{hwwz}. An early partial-wave test of closed string amplitudes is due to Soldate~\cite{soldate}.

\paragraph{Control by low spins.}
Bern, Kosmopoulos and Zhiboedov~\cite[Eq.\ (5.23)]{bkz} observed for four gravitons in dimension $4$ that the lowest spins dominate, and named this low-spin dominance. Wang~\cite[Section 4.1.2]{wang} observed for the superstring that spin $0$ gives the strongest bound on each trajectory, in a check reported up to $n-1-J=71$. Only even gaps $n-1-J$ are allowed. Rigatos and Wang~\cite{rw} report that low spins dominate for the Coon amplitude. Mansfield~\cite[Section 4]{mansfield} describes the conjecture, seen for several generalized string amplitudes, that low spins control positivity, and asks for a rigorous statement. Theorem~\ref{thm:decides} is such a statement for large $n$. Mansfield and Spradlin~\cite[Section 6]{ms} suggest the study of large $n$ with $J$ varying as a function of $n$. The couplings with $J/n$ fixed are studied by Guilleminot and Tourkine~\cite{gt}, who note that their estimate gives no uniform control as $J/n\to0$. Caron-Huot, Komargodski, Sever and Zhiboedov~\cite[Section 4.2]{ckzs} derive from the Regge limit the leading term of the logarithm of the couplings at large mass and spin, for spins well below the leading trajectory, which for linear trajectories is proportional to $-J^2/(n\log n)$. These results do not decide signs. For large $n$ and $3<D\le2k\log n+6$ our Sections~\ref{sec:middle} and~\ref{sec:high} show, uniformly in $J$, that the coefficients of $P_n$ and of the products $P_n^2$ and $P_nA_n$ in~\eqref{eq:sum} are positive for all allowed $J\ge\sqrt n\log n/40$. In Section~\ref{sec:proofs} this gives the sign for $R_n$ and $S_n$ for all allowed $J>\sqrt n\log n/20$.

Semantic Scholar refused our queries, as the README file of the Lean package records. A first screen for earlier work, made before the searches in our logs, did not aim at the constants and the logarithmic growth in Theorem~\ref{thm:expansion}. The logged searches did. In none of these searches did we find a proof of a critical dimension that grows with the level, or a statement of the heterotic law. This says what we searched and does not show that no such work exists. General formulas for the partial waves of string amplitudes are in~\cite{backus}.

\section{Tools}\label{sec:tools}
\begin{proposition}[Generating function]\label{prop:generating}
Let $\lambda>0$, $-1\le x\le1$ and $-1<z<1$. Then $\sum_{J\ge0}C_J^{(\lambda)}(x)z^J$ converges to $(1-2xz+z^2)^{-\lambda}$.
\end{proposition}
\begin{proof}
The zeros of $1-2xz+z^2$ in $z$ have modulus $1$. So $G(z)=(1-2xz+z^2)^{-\lambda}$ is analytic for $|z|<1$. Its Taylor coefficients satisfy~\eqref{eq:rec} because $(1-2xz+z^2)G'=2\lambda(x-z)G$, and the first two are $1$ and $2\lambda x$.
\end{proof}

\begin{proposition}[Expansion]\label{prop:expansion}
Let $\lambda>0$. Every real polynomial $f$ has exactly one expansion $f=\sum_Jb_JC_J^{(\lambda)}$ with real coefficients.
\end{proposition}
\begin{proof}
By~\eqref{eq:rec} the polynomial $C_J^{(\lambda)}$ has degree exactly $J$.
\end{proof}

\begin{proposition}[The residue polynomials]\label{prop:residues}
Let $n\ge1$. In~\eqref{eq:defs} the products $nuP_n^2/(t+1)$ and $ntP_n^2/(u+1)$ are polynomials in $x$, so $R_n$ and $S_n$ are polynomials. $P_n$ has degree $n-1$ and parity $(-1)^{n-1}$. $R_n$ is even of degree $2n$ and $S_n$ is even of degree $2n+2$. Moreover $P_1=1$, $R_1=(x^2+15)/8$ and $R_2=(x^4+11x^2)/3$.
\end{proposition}
\begin{proof}
The map $x\mapsto-x$ exchanges $t$ and $u$, and $u+j=-(t+n-j)$. This gives the parity of $P_n$, and then $R_n$ is even. For $n\ge2$ the factors $t+1$ and $t+n-1=-(u+1)$ divide $P_n$, so both products are polynomials. For $n=1$ we have $P_1=1$ and $u=-(t+1)$, so both products are $-1$. The degrees follow, since $-tu/(n+1)=n^2(x^2-1)/(4(n+1))$ has degree two and the other two terms contribute a smaller degree. The examples are direct.
\end{proof}

\begin{proposition}[The lowest allowed spin]\label{prop:lowestspin}
Let $n\ge1$. The lowest allowed spin is $0$ for $P_n$ if $n$ is odd, $1$ for $P_n$ if $n$ is even, and $0$ for $R_n$ and $S_n$.
\end{proposition}
\begin{proof}
For even $n$ we have $n-1\ge1$, so $J=1$ is allowed. The rest is clear.
\end{proof}

\paragraph{Classical facts.}
We use the following facts for $\lambda>0$, see~\cite[Sections 18.5, 18.8, 18.9, 18.18]{dlmf}. First, $xC_0=C_1/(2\lambda)$ and
\begin{equation}\label{eq:F1}
 xC_J=\frac{(J+1)C_{J+1}+(J+2\lambda-1)C_{J-1}}{2(J+\lambda)}\quad(J\ge1),
\end{equation}
with positive coefficients. Second, for every $\Lambda$,
\begin{equation}\label{eq:F2}
 C_J^{(\Lambda)}=\sum_{0\le i\le J/2}\frac{(\Lambda-\lambda)_i(\Lambda)_{J-i}(J-2i+\lambda)}{i!\,(\lambda)_{J-i+1}}C_{J-2i}^{(\lambda)},
\end{equation}
and all coefficients are positive if $\Lambda>\lambda$. Third, $b_J(f;D)$ is a positive multiple of
\begin{equation}\label{eq:F3}
 \int_{-1}^1fC_J(1-x^2)^{\lambda-\frac12}dx
 \text{ and of }
 \int_{-1}^1f^{(J)}(x)(1-x^2)^{J+\lambda-\frac12}dx .
\end{equation}
The second form follows from the first by Rodrigues' formula. Fourth, $(C_J^{(\lambda)})'=2\lambda C_{J-1}^{(\lambda+1)}$ for $J\ge1$, the zeros of $C_J$ are simple and lie in $(-1,1)$, $|C_J|\le C_J(1)$ on $[-1,1]$, and $y=C_J$ solves
\begin{equation}\label{eq:ode}
 (1-x^2)y''-(2\lambda+1)xy'+J(J+2\lambda)y=0 .
\end{equation}

\paragraph{Descent in the dimension.}
Let $f$ be one of our polynomials, let $0<\lambda<\Lambda$, and write $b_J(f;\lambda)$ for the coefficient at $D=2\lambda+3$. By~\eqref{eq:F2}, for allowed $J$,
\begin{equation}\label{eq:descent}
 b_J(f;\lambda)=\sum_{J'\ge J}(\text{positive number})\cdot b_{J'}(f;\Lambda)
\end{equation}
with a sum over allowed $J'$. So if $f$ is positive at $\Lambda$, it is positive at every $\lambda\le\Lambda$. More generally, if $b_{J'}(f;\Lambda)>0$ for all allowed $J'\ge J_*$, then $b_J(f;\lambda)>0$ for all allowed $J\ge J_*$ and all $\lambda\le\Lambda$.

\paragraph{Two formulas for $R_n$.}
For $n\ge3$ let $A_n=\prod_{j=2}^{n-2}(t+j)$, which is $1$ for $n=3$. Then
\begin{equation}\label{eq:PA}
 P_n=(t+1)(t+n-1)A_n=-(t+1)(u+1)A_n .
\end{equation}
Since $u(u+1)+t(t+1)=t^2+u^2-n$, the definition of $R_n$ gives
\begin{equation}\label{eq:product}
 R_n=P_nA_nq_n,
\end{equation}
where $q_n=\frac{tu}{n+1}(t+1)(u+1)+n(t^2+u^2-n)$. With $tu=-n^2(x^2-1)/4$, $(t+1)(u+1)=tu-n+1$ and $t^2+u^2=n^2(x^2+1)/2$ we find $q_n=ax^4+bx^2+c_0$ with
\begin{gather*}
 a=\frac{n^4}{16(n+1)},\quad
 b=\frac{n^3}2-\frac{n^4}{8(n+1)}+\frac{n^2(n-1)}{4(n+1)},\\
 c_0=\frac{n^4}{16(n+1)}-\frac{n^2(n-1)}{4(n+1)}+\frac{n^3}2-n^2 .
\end{gather*}
For $n\ge3$ all three are positive, because $n^4/(8(n+1))<n^3/8$ and $n^3/2-n^2\ge n^2/2>n^2(n-1)/(4(n+1))$. So $q_n>0$ on the real line.

On the other hand $-nu/(t+1)=n+n(n-1)/(t+1)$, and similarly with $t$ and $u$ exchanged, and $\frac1{t+1}+\frac1{u+1}=\frac{n-2}{(t+1)(t+n-1)}$. Hence
\begin{multline}\label{eq:sum}
 R_n=\frac{n^2x^2+n(7n+8)}{4(n+1)}P_n^2\\
 +n(n-1)(n-2)P_nA_n .
\end{multline}
Finally, $t+j=nx/2+(j-n/2)$ gives
\begin{equation}\label{eq:Ascale}
 A_n(x)=P_{n-2}\Bigl(\frac{nx}{n-2}\Bigr).
\end{equation}

\paragraph{The range $D<10$.}
We add the short argument announced in Section~\ref{sec:known}. It is not used later. Let $a>1$ and $\mu=a^2-1$. From
\[
 1-2axz+z^2=\bigl(1-2x(az)+(az)^2\bigr)-\mu z^2
\]
and the binomial series, $C_J^{(\lambda)}(ax)$ is a combination of the polynomials $C_{J-2i}^{(\lambda+i)}(x)$ with nonnegative coefficients. By~\eqref{eq:F2} each of these is a combination of polynomials $C_{J'}^{(\lambda)}(x)$ with nonnegative coefficients. So the substitution $x\mapsto ax$ preserves nonnegative coefficients. By Mansfield's theorem $P_{n-2}$ has nonnegative coefficients at $D=10$, and by~\eqref{eq:Ascale} so has $A_n$. Products preserve nonnegative coefficients~\cite[Section 18.18]{dlmf}. By~\eqref{eq:sum} all coefficients of $R_n$ and $S_n$ are nonnegative at $D=10$. The highest one is positive, so by~\eqref{eq:descent} all allowed coefficients are positive for $D<10$.

\section{Low spins}\label{sec:low}
From now on $L=\log n$, and $c$, $C$ denote positive constants that may change from line to line. They are absolute unless we say otherwise. In this section and the next $\lambda$ lies in the \emph{window}
\begin{equation}\label{eq:window}
 \lambda=kL+\sigma-\tfrac12,\qquad-1\le\sigma\le2,
\end{equation}
that is $2kL\le D\le2kL+6$. Put $\alpha=\lambda+\frac12=kL+\sigma$ and $J_1=\sqrt n\,L/20$. We write $c_J(x)=C_J^{(\lambda)}(x)/C_J^{(\lambda)}(1)$. The aim is to show that for all large $n$, all $\lambda$ in the window and all allowed $J$ with $e<J\le J_1$
\begin{equation}\label{eq:A}
 b_e(f_n;\lambda)\ge0\implies b_J(f_n;\lambda)>0 .
\end{equation}

\paragraph{The integral.}
Put $x=1-2s/n$. Then $t=-s$ and $1-x^2=\frac{4s}n(1-\frac sn)$, and
\begin{equation}\label{eq:p}
 P_n=(n-1)!\,p(s),\qquad p(s)=\frac{\Gamma(n-s)}{\Gamma(n)\Gamma(1-s)} .
\end{equation}
Similarly $A_n=\Gamma(n-1-s)/\Gamma(2-s)$. Let $F$ be $p$ for $P_n$, $R_n/(n(n-1)!)^2$ for $R_n$, and $S_n/(4(n(n-1)!)^2)$ for $S_n$. By~\eqref{eq:F3} and parity $b_J(f_n;\lambda)$ is, for allowed $J$, a positive multiple of
\begin{equation}\label{eq:I}
\begin{gathered}
 I_J=\int_0^{n/2}F(s)\,c_J\Bigl(1-\frac{2s}n\Bigr)w(s)\,ds,\\
 w(s)=s^{\alpha-1}\Bigl(1-\frac sn\Bigr)^{\alpha-1}.
\end{gathered}
\end{equation}

\paragraph{The shape of $F$.}
In terms of $s$ we have
\begin{multline}\label{eq:Rs}
 \frac{R_n}{(n-1)!^2}=p^2\Bigl[\frac{n(n-s)}{1-s}-\frac{s(n-s)}{n+1}\\
 -\frac{ns}{n-1-s}\Bigr].
\end{multline}
Uniformly on $[0,2]$, $\Gamma(n-s)/\Gamma(n)=n^{-s}(1+O(1/n))$. The entire function $1/\Gamma(1-s)^2$ is divisible by $1-s$. So on $[0,2]$
\begin{equation}\label{eq:h}
 F(s)=n^{-ks}\bigl(h(s)+O(1/n)\bigr),
\end{equation}
with $h(s)=1/\Gamma(1-s)$ for $k=1$ and $h(s)=1/(\Gamma(1-s)\Gamma(2-s))$ for $k=2$. For $S_n$ note that $(x^2+3)/4=1+O(1/n)$ here. The exact signs are, for $n>4$,
\begin{equation}\label{eq:signs}
 F>0\text{ on }(0,1),\quad F(1)=0,\quad F<0\text{ on }(1,2).
\end{equation}
For $P_n$ this is the sign of $1/\Gamma(1-s)$. For $R_n$ and $S_n$ it is by~\eqref{eq:product} the sign of $P_nA_n$, that is of $1/(\Gamma(1-s)\Gamma(2-s))$.

\paragraph{Size of the positive part.}
Put $Z=n^{-k}L^{-1/2}$. For $s\in[1-L^{-1/2},1]$ and large $n$ we have $\log s-s\ge-1-(1-s)^2$, so $s^{\alpha-1}n^{-ks}\ge cn^{-k}$. Also $h(s)\ge c(1-s)$ on $[0,1]$. With~\eqref{eq:h} this gives
\begin{multline}\label{eq:mass}
 \int_0^1(1-s)Fw\,ds\\
 \ge cn^{-k}\int_{1-L^{-1/2}}^1(1-s)^2ds-Cn^{-k-1}\ge\frac{cZ}L .
\end{multline}

\paragraph{The tail.}
We claim that for large $n$, uniformly in the window,
\begin{equation}\label{eq:tail}
 T=\int_2^{n/2}s|F(s)|w(s)\,ds\le Zn^{-1/5}.
\end{equation}
For $2\le s\le n/2$ we have $|1/\Gamma(1-s)|=\Gamma(s)|\sin\pi s|/\pi\le\Gamma(s)$. So $|p(s)|\le\beta(s)$ with $\beta(s)=\Gamma(s)\Gamma(n-s)/\Gamma(n)$. The bracket in~\eqref{eq:Rs} is at most $n^2+n+2n\le3n^2$ in modulus. So $|F|\le3\beta^k$. Also $w(s)\le s^{\alpha-1}$. We split the range.

On $[2,30]$ we have $\beta(s)\le Cn^{-s}$, and the integrand is at most $C\exp(kL(\log s-s))\le Cn^{-k(2-\log2)}\le Cn^{-1.306k}$, since $\log s-s$ decreases for $s>1$.

On $[30,\sqrt n]$ the bound $\psi(v)\ge\log(v-1)$ for the digamma function gives $\Gamma(n)/\Gamma(n-s)\ge(n/2-1)^s$. With $\Gamma(s)\le s^s$ we get $\beta(s)\le(3/\sqrt n)^s\le n^{-s/3}$. As $\log s\le s/6$ for $s\ge30$, the integrand is at most $Cs^2n^{-ks/6}$, and the integral is at most $Cn^{-5k}$.

On $[\sqrt n,n/2]$ the function $\beta$ is log-convex and symmetric about $n/2$, hence decreasing, and $\beta(s)\le n^{-\sqrt n/3}$. The integral is at most $Cn^{kL+5}n^{-k\sqrt n/3}$.

The sum is at most $Cn^{-1.306k}\le Zn^{-1/5}$ for large $n$. This proves~\eqref{eq:tail}.

\paragraph{Gegenbauer polynomials near $x=1$.}
Let $n$ be large and $1\le J\le J_1$. Put
\[
 N=J(J+2\lambda),\qquad K=\frac{2N}{2\lambda+1},\qquad r_J=\frac{c_J'}{c_J} .
\]
We claim that on $[1-4/n,1]$
\begin{equation}\label{eq:near}
 c_J>0,\qquad K/2\le r_J\le K,
\end{equation}
that $c_J(1-2/n)\ge n^{-1/50}$, and that $|c_J'|\le K/2$ on $[-1,1]$.

The derivative $c_J'$ is a positive multiple of $C_{J-1}^{(\lambda+1)}$, so $|c_J'|\le c_J'(1)$ on $[-1,1]$, and~\eqref{eq:ode} at $x=1$ gives $c_J'(1)=K/2$. For large $n$ we have $L\le2\lambda+1$ and $\lambda\le3L$, hence $N\le nL^2/400+6\sqrt n\,L^2/20\le nL^2/200\le n(2\lambda+1)^2/200$. Where $c_J>0$, the function $r=r_J$ satisfies
\[
 (1-x^2)r'=(2\lambda+1)xr-N-(1-x^2)r^2 .
\]
Move left from $r(1)=K/2$. At a first contact $r(x_0)=K$ in $[1-4/n,1]$ we would have $r'(x_0)\le0$. But $1-x_0^2\le8/n$ and $x_0\ge0.9$, so
\[
(1-x_0^2)r'(x_0)\ge N(2x_0-1)-\frac8n\cdot\frac{4N^2}{(2\lambda+1)^2} \ge N\Bigl(0.8-\frac{32}{200}\Bigr)>0,
\]
a contradiction. Thus $r<K$ throughout $[1-4/n,1]$, since at the largest zero of $c_J$ we would have $r\to+\infty$ from the right. Integration gives $c_J(1-2/n)\ge e^{-2K/n}=\exp(-4N/(n(2\lambda+1)))\ge e^{-L/50}$. Here $r=\sum_\xi 1/(x-\xi)$ sums over the zeros of $c_J$, so it decreases and $r\ge r(1)=K/2$.

\paragraph{Proof of \eqref{eq:A}.}
On $[0,2]$ put $\rho(s)=c_J/c_e$ at $x=1-2s/n$. Then $\rho'=-\frac2n(r_J-r_e)\rho$. Since $K/2=J(J+2\lambda)/(2\lambda+1)\ge J\ge e+2$, we have $r_e=0$ for $e=0$ or $r_e=1/x\le3/2\le K/4$ for $e=1$. Thus $r_J-r_e\ge K/4>0$. Hence $\rho$ decreases from $\rho(0)=1$, $n^{-1/50}\le\rho(1)\le1$, and
\[
 \rho(s)-\rho(1)\ge\frac K{2n}(1-s)\rho(1)\qquad(0\le s\le1).
\]
Consider
\[
 I_J-\rho(1)I_e=\int_0^{n/2}Fw\,\bigl(c_J-\rho(1)c_e\bigr)ds .
\]
On $[0,2]$ the integrand is $Fwc_e(\rho(s)-\rho(1))\ge0$, by~\eqref{eq:signs} and because $\rho$ decreases. By~\eqref{eq:mass} and $c_e\ge\frac12$ the part over $[0,1]$ is at least $\frac K{4n}\rho(1)\frac{cZ}L$. The difference $c_J-\rho(1)c_e$ vanishes at $s=1$. On $[1,n/2]$ its derivative in $s$ has modulus at most $\frac2n(\frac K2+1)\le\frac{2K}n$. Thus the difference has modulus at most $\frac{2K}ns$ on $[2,n/2]$. So by~\eqref{eq:tail} this part is at most $\frac{2K}nT\le\frac{2K}nZn^{-1/5}$ in modulus. Together
\[
 I_J-\rho(1)I_e\ge\frac{KZ}n\Bigl(\frac{c\,n^{-1/50}}L-2n^{-1/5}\Bigr)>0
\]
for large $n$. As $I_e\ge0$ and $\rho(1)>0$, we get $I_J>0$. This proves~\eqref{eq:A}.

\section{The lowest coefficient}\label{sec:lowest}
Put $M=k(L+\gamma)$ and $\alpha=M+\tau$, so that $\tau=\sigma-k\gamma$ is bounded. We show that, uniformly in the window, $b_e(f_n;\lambda)$ is a positive multiple of
\begin{equation}\label{eq:C}
 -\tau+\frac{k\zeta(2)(1+\frac32\tau)+k\zeta(3)}M+O\Bigl(\frac1{M^2}\Bigr).
\end{equation}

\paragraph{Reduction to a Gamma distribution.}
On $[0,2]$ we have $c_e(1-2s/n)=1+O(1/n)$ and $(1-s/n)^{\alpha-1}=1+O(L/n)$. By~\eqref{eq:h} and~\eqref{eq:tail}
\[
 I_e=\int_0^2s^{\alpha-1}e^{-kLs}\bigl(h(s)+O(L/n)\bigr)ds+O(Zn^{-1/5}).
\]
From $\log\Gamma(1+z)=-\gamma z+\frac{\zeta(2)}2z^2-\frac{\zeta(3)}3z^3+\cdots$ and $1/\Gamma(z)=z/\Gamma(1+z)$, with $z=1-s$,
\begin{gather*}
 h(s)=z\Gamma(1+z)^{-k}=e^{k\gamma z}g(z),\\
 g(z)=z-\frac{k\zeta(2)}2z^3+\frac{k\zeta(3)}3z^4+g_5z^5+O(z^6)
\end{gather*}
for $|z|\le1$. Since $e^{-kLs}e^{k\gamma(1-s)}=e^{k\gamma}e^{-Ms}$, the main integral is
\[
 e^{k\gamma}\int_0^2s^{\alpha-1}e^{-Ms}g(1-s)\,ds .
\]

\paragraph{Moments.}
Let $X$ have the Gamma distribution with density $s^{\alpha-1}e^{-Ms}/Z'$ on $s>0$, where $Z'=\Gamma(\alpha)M^{-\alpha}$. By Stirling's formula $Z'$ is comparable to $Z$. The cumulants of $X$ are $\alpha/M$, $\alpha/M^2$, $2\alpha/M^3$, $6\alpha/M^4$ and so on. So with $z=1-X$
\begin{gather*}
 \mathbb E z=-\frac\tau M,\qquad\mathbb E z^3=-\frac{2+3\tau}{M^2}+O(M^{-3}),\\
 \mathbb E z^4=\frac3{M^2}+O(M^{-3}),\qquad\mathbb E z^5,\ \mathbb E z^6=O(M^{-3}).
\end{gather*}
If we replace $\int_0^2$ by $\int_0^\infty$ for the Taylor polynomial, the error is $O(Z'n^{-1/5})$, because $M(\log s-s)\le-1.3M$ for $s\ge2$ and the integrand decays exponentially. Hence
\[
 I_e=e^{k\gamma}Z'\Bigl[-\frac\tau M+\frac{k\zeta(2)(2+3\tau)}{2M^2}+\frac{k\zeta(3)}{M^2}+O(M^{-3})\Bigr].
\]
Multiplication by $M$ gives~\eqref{eq:C}.

\paragraph{The zero.}
Since $0<k\gamma<1.2$, for large $n$ we have $b_e>0$ at $\sigma=-1$ and $b_e<0$ at $\sigma=2$. Every zero of $b_e$ in the window has $\tau=O(1/M)$, and then~\eqref{eq:C} gives
\[
 \tau=\frac{k(\zeta(2)+\zeta(3))}M+O\Bigl(\frac1{M^2}\Bigr)=\frac{\zeta(2)+\zeta(3)}L+O\Bigl(\frac1{L^2}\Bigr).
\]
As $D=2\lambda+3=2\alpha+2=2M+2+2\tau$, such a zero lies at
\begin{equation}\label{eq:zero}
 D=2k(L+\gamma)+2+\frac{2(\zeta(2)+\zeta(3))}L+O\Bigl(\frac1{L^2}\Bigr).
\end{equation}

\section{Middle spins}\label{sec:middle}
From here on $\lambda=m$ with the integer $m=\lceil kL+\frac32\rceil$, so $m=kL+O(1)$. This is at or above the upper end of the window. Put $\nu=J+m$. Let $g$ be $P_n$ (with $k=1$), or one of $P_n^2$ and $P_nA_n$ (with $k=2$). We say that $J$ is allowed for $g$ if $J\le\deg g$ and $J\equiv\deg g$ modulo $2$. The aim is to show that for all large $n$ and all allowed $J$
\begin{equation}\label{eq:B1}
 b_J(g;m)>0\quad\text{if }\sqrt n\,L/40\le J\le\sqrt n\,L^2 .
\end{equation}

\paragraph{Contour representation.}
We have $P_n=(n-1)!\,[z^{n-1}](1-z)^{-t-1}$. In Cauchy's integral put $z=1-e^{-2y}$. Then $z^{-n}=e^{ny}(2\sinh y)^{-n}$ and $dz=2e^{-2y}dy$, and with $2t=nx-n$
\[
 P_n(x)=\frac{2(n-1)!}{2\pi i}\oint(2\sinh y)^{-n}e^{nxy}dy
\]
over a small circle around $0$. By~\eqref{eq:Ascale}
\[
 A_n(x)=\frac{2(n-3)!}{2\pi i}\oint(2\sinh y)^{-(n-2)}e^{nxy}dy .
\]
We multiply and use the expansion~\cite[Section 10.23]{dlmf}
\[
 e^{xY}=\Gamma(\lambda)\Bigl(\frac Y2\Bigr)^{-\lambda}\sum_J(J+\lambda)I_{J+\lambda}(Y)C_J^{(\lambda)}(x).
\]
So $b_J(g;m)$ is a positive multiple of
\begin{equation}\label{eq:B}
\begin{gathered}
 B=\frac1{(2\pi i)^k}\oint\!\cdots\!\oint\prod_{i=1}^k(2\sinh y_i)^{-n_i}G(Y)\,dy_1\cdots dy_k,\\
 Y=\sum_iy_i,\qquad G(Y)=Y^{-m}I_\nu(nY),
\end{gathered}
\end{equation}
with $n_1=n$, and $n_2=n$ for $P_n^2$ or $n_2=n-2$ for $P_nA_n$. $G$ is $Y^J$ times an even entire function. The only singularities in each $y_i$ lie in $i\pi\mathbb Z$. So each contour may be the boundary of the rectangle $|\Re y|\le\xi$, $|\Im y|\le\pi/2$, where
\[
 \xi=\tfrac12\log(n/r),\qquad1\le r\le L^3,
\]
and $r$ is chosen now.

\paragraph{Choice of $r$.}
Put $\kappa=\nu^2/(2n)$. In our range $cL^2\le\kappa\le CL^4$. Let
\begin{gather*}
 \Phi(Y)=-\frac\kappa Y-\Bigl(m+\frac12\Bigr)\log Y,\quad Y_r=k\xi=\frac{k(L-\log r)}2,\\
 b(r)=\frac12\Phi'(Y_r)=\frac\kappa{2Y_r^2}-\frac{m+\frac12}{2Y_r} .
\end{gather*}
Then $b(1)=2\kappa/(k^2L^2)-(m+\frac12)/(kL)\ge-1+c$ for large $n$, because $\kappa\ge cL^2$ and $(m+\frac12)/(kL)\to1$. Suppose~\eqref{eq:B1} is false. Then there is a sequence of counterexamples with $n\to\infty$, and after passing to a subsequence it has one of two types.

\emph{Type I:} $b(1)\to b_*\in[-1+c,\infty)$. Take $r=1$ and $b=b(1)$. Here $\kappa=O(L^2)$.

\emph{Type II:} $b(1)\to\infty$. The continuous function $b(r)-r$ is positive at $r=1$. It is negative at $r=L^3$, because $b(r)\le\kappa/(2Y_r^2)\le CL^2$ for $1\le r\le L^3$. Let $r$ be a zero of it and $b=b(r)=r$. As $b(r)\ge c\kappa/L^2-C$ and $\kappa/L^2\to\infty$, we have $r\to\infty$, and $\kappa\le CrL^2$.

In both types $\kappa\le CrL^2$, where $C$ depends on $b_*$ in Type~I. From here to the end of this section the constants $c$, $C$ and the level from which an estimate holds may depend on the sequence. This is enough, because we need a contradiction only for one sequence at a time.

\paragraph{Reduction to the right half.}
Call $(y_i)$ \emph{core} if $\Re y_i\ge1$ for all $i$ or $\Re y_i\le-1$ for all $i$. For $y$ on the contour let $\eta=|\Re y|$. On horizontal sides $e^{n\eta}|2\sinh y|^{-n}=(1+e^{-2\eta})^{-n}\le1$. On vertical sides put $q=ne^{-2y}$ if $\Re y=\xi$, so that $|q|=r$ and $e^{n\xi}|2\sinh y|^{-n}=|1-q/n|^{-n}\le2e^r$. The left side is the same by symmetry. For the exponent $n-2$ there is an extra factor $|2\sinh y|^2\le4n$. From $|I_\nu(z)|\le(|z|/2)^\nu e^{|\Re z|}/\Gamma(\nu+1)$ we get
\[
|G(Y)|\le|Y|^J(n/2)^\nu e^{n|\Re Y|} \le e^{C\sqrt n\,L^3}e^{n|\Re Y|}.
\]
If $(y_i)$ is not core, then some $|\Re y_i|<1$, which gives a factor $(1+e^{-2})^{-n}$, or $k=2$, $|\Re y_i|\ge1$ and the signs differ. In that case $|\Re Y|\le|\Re y_1|+|\Re y_2|-2$, which gives a factor $e^{-2n}$. So the integrand at such points is at most $\exp(-cn+C\sqrt n\,L^3+Cr)\le e^{-cn/2}$.

The map $(y_i)\mapsto(-y_i)$ preserves the oriented contours and exchanges the two halves of the core. It preserves the integrand with $dy_1\cdots dy_k$. For $k=2$ the product of the two powers of $\sinh$ is even, because the sum of their exponents is even, and the other factor is even, because $J$ is even. For $k=1$ the signs $(-1)^n$, $(-1)^J=(-1)^{n-1}$ and $-1$ from $dy$ multiply to $1$. So
\begin{equation}\label{eq:half}
 B=2B_++O(e^{-cn/2}),
\end{equation}
with $B_+$ the integral over $\Re y_i\ge1$.

\paragraph{The integrand on the right half.}
There $\Re Y\ge k$ and $|\Im Y|\le k\pi/2$, so $|\arg Y|\le\arctan(\pi/2)<\pi/2$. In a sector $|\arg z|\le\frac\pi2-\varepsilon$, uniformly as $\nu\to\infty$~\cite[Section 10.41]{dlmf},
\begin{gather*}
 I_\nu(\nu z)=\frac{e^{\nu\eta(z)}}{(2\pi\nu)^{1/2}(1+z^2)^{1/4}}\bigl(1+O(1/\nu)\bigr),\\
 \eta(z)=\sqrt{1+z^2}+\log\frac z{1+\sqrt{1+z^2}} .
\end{gather*}
We take $z=nY/\nu$. Then $|z|\ge c\sqrt n/L^2\to\infty$, and $\nu\eta=nY-\nu^2/(2nY)+O(\nu^4/n^3)$. So uniformly
\begin{equation}\label{eq:GH}
\begin{gathered}
 G(Y)=(2\pi n)^{-1/2}e^{nY}H(Y)(1+o(1)),\\
 H(Y)=e^{\Phi(Y)}=e^{-\kappa/Y}Y^{-m-\frac12}.
\end{gathered}
\end{equation}
Put $q_i=ne^{-2y_i}$, so $Y=(kL-\sum\log q_i)/2$. Then $e^{ny}(2\sinh y)^{-n}=(1-q/n)^{-n}$ and $e^{ny}(2\sinh y)^{-(n-2)}=\frac nq(1-q/n)^{-(n-2)}$. Reversing the right half cancels the minus in $dy=-dq/(2q)$ and gives the truncated Hankel contour $H_r(n)$, inward on $\arg q=-\pi$, counterclockwise on $|q|=r$, outward on $\arg q=\pi$, with both rays ending at $|q|=e^{-2}n$. Set $\delta=1$ for $P_nA_n$ and $0$ otherwise. Then
\begin{multline}\label{eq:Bplus}
 (2\pi n)^{1/2}B_+=\frac1{2^k(2\pi i)^k}\int_{H_r(n)^k}\prod_i\Bigl(1-\frac{q_i}n\Bigr)^{-n_i}\\
 \times\Bigl(\frac n{q_2}\Bigr)^\delta H(Y)(1+o(1))\prod_i\frac{dq_i}{q_i} .
\end{multline}

\paragraph{Truncation.}
Since $\kappa/Y_r\le CrL$, $H(Y_r)\ge\exp(-CrL-CL\log L)$. For $|q_i|\ge rL^2$ we are on a ray, with $(1+|q_i|/n)^{-n}\le e^{-|q_i|/2}\le e^{-rL^2/2}$. The other factor, if present, costs at most $2e^r$. Also $|H(Y)|\le1$ by $\Re Y\ge1$, and $(n/|q_2|)^\delta\le n$ when $k=2$. Thus the discarded part of~\eqref{eq:Bplus} is $O(nL^2e^{r-rL^2/2})$. Like the error in~\eqref{eq:half}, it is negligible against $r^{-k}e^{kr}H(Y_r)(n/r)^\delta$, a lower bound up to a constant for the main term below.

\paragraph{The main part.}
For $|q_i|\le rL^2\le L^5$, $(1-q_i/n)^{-n_i}=e^{q_i}(1+o(1))$ uniformly. Write $\omega_i=\log q_i-\log r$, equal to $i\phi_i$ on the circle ($|\phi_i|\le\pi$) and $l_i\pm i\pi$ on the rays ($0\le l_i\le2\log L$). Then $W=\sum\omega_i=O(\log L)$ and $Y=Y_r-W/2$. Along this segment $|\Phi^{\prime\prime}|\le C(\kappa/L^3+1/L)\le Cr/L$, giving
\begin{equation}\label{eq:E1}
 H(Y)=H(Y_r)e^{-bW+E_1},\qquad|E_1|\le\frac{Cr}L\sum_i|\omega_i|^2 .
\end{equation}
So the integrand of~\eqref{eq:Bplus}, with $\prod dq_i/q_i=\prod d\omega_i$, equals $e^{kr}H(Y_r)(n/r)^\delta(1+o(1))$ times
\begin{equation}\label{eq:integrand}
 \prod_i\exp(q_i-r-b\omega_i)\cdot e^{-\delta\omega_2}\cdot e^{E_1}.
\end{equation}

On the circle $\Re(q_i-r-b\omega_i)=-r(1-\cos\phi_i)\le-2r\phi_i^2/\pi^2$, and the $i$th summand in the bound for $|E_1|$ in~\eqref{eq:E1} is $C(r/L)\phi_i^2$. On the rays $b\ge-1$ gives $\Re(q_i-r-b\omega_i)\le-re^{l_i}-r+l_i$, and the $i$th summand in that bound is $C(r/L)(l_i^2+\pi^2)\le r/2$ for large $n$. Also $|e^{-\delta\omega_2}|\le1$. So for large $n$ the modulus of~\eqref{eq:integrand} is at most $\prod_i\mu(\omega_i)$ with
\begin{equation}\label{eq:majorant}
 \mu=e^{-cr\phi^2}\text{ (circle)},\qquad\mu=e^{-re^l-r/2+l}\text{ (rays)}.
\end{equation}
The rays contribute at most $\int\mu\,dl\le e^{-r/2}/r$ and the circle $O(r^{-1/2})$.

\emph{Type I} ($r=1$, $b\to b_*$). Extend both rays of $H_1(n)$ to infinity to form $H_1(\infty)$. Set the main integrand to zero if any $|q_i|>L^2$. Since $E_1\to0$ pointwise, dominated convergence by~\eqref{eq:majorant} and Hankel's formula~\cite[Section 5.9]{dlmf} give
\begin{multline*}
 \frac{(2\pi n)^{1/2}B_+}{H(Y_1)n^\delta}\longrightarrow\\
 2^{-k}\prod_i\frac1{2\pi i}\int_{H_1(\infty)}e^qq^{-1-b_*-\delta_i}dq
 =2^{-k}\prod_i\frac1{\Gamma(1+b_*+\delta_i)}
\end{multline*}
with $\delta_1=0$ and $\delta_2=\delta$. This is positive because $b_*>-1$.

\emph{Type II} ($b=r\to\infty$). The rays are negligible against $r^{-1/2}$. On the circle put $\phi_i=\psi_i/\sqrt r$. Then $q_i-r-b\omega_i=r(e^{i\phi_i}-1-i\phi_i)\to-\psi_i^2/2$, $E_1\to0$ and $e^{-\delta\omega_2}\to1$, with the majorant $e^{-c\psi^2}$. Hence
\[
 \frac{(2\pi n)^{1/2}B_+}{e^{kr}H(Y_r)(n/r)^\delta}=2^{-k}(2\pi r)^{-k/2}(1+o(1))>0 .
\]
In both types $B>0$ for large $n$. This contradicts the choice of the sequence and proves~\eqref{eq:B1}.

\section{High spins}\label{sec:high}
We keep $m$ and $g$ from Section~\ref{sec:middle}. The aim is to show that for all large $n$ and all allowed $J$
\begin{equation}\label{eq:B2}
 b_J(g;m)>0\quad\text{if }\sqrt n\,L^2\le J\le\deg g .
\end{equation}

\paragraph{The kernel.}
Let $x=(w+1/w)/2$ with $|w|>1$, and put $\zeta=w^{-2}$, $R=|\zeta|$ and $\delta=1-R$. For every polynomial $f$
\begin{multline}\label{eq:kernel}
 b_J(f;m)=\frac{\kappa_J}{2\pi i}\oint f(x(w))w^{-J-1}(1-\zeta)F_J(\zeta)\,dw,\\
 F_J(\zeta)={}_2F_1(1-m,J+1;J+m+1;\zeta),
\end{multline}
with $\kappa_J>0$ and a circle $|w|=\text{const}$. This is the contour formula of Cantero and Iserles as derived by H.~Wang~\cite[Theorem 3.2]{hwang}, with $x=(w+1/w)/2$. The factor $1-\zeta$ comes from the differential. We give a derivation to prepare the uniform sign estimate. Insert $f^{(J)}(s)=\frac{J!}{2\pi i}\oint f(x)(x-s)^{-J-1}dx$ in the second integral of~\eqref{eq:F3}. We have $x-s=\frac w2(1-2s/w+w^{-2})$. By the generating function and~\eqref{eq:F2}, applied to $C_{2i}^{(J+1)}$ with parameter $J+m$ on the right,
\[
\int_{-1}^1(1-s^2)^{J+m-\frac12}\Bigl(1-\frac{2s}w+\frac1{w^2}\Bigr)^{-J-1}ds =(\text{positive constant})\cdot F_J(w^{-2}) ,
\]
because only the part of index $0$ contributes, with coefficient $(1-m)_i(J+1)_i/(i!\,(J+m+1)_i)$. Finally $dx=\frac12(1-\zeta)dw$.

By Euler's integral $F_J(\zeta)=\mathbb E(1-\beta\zeta)^{m-1}$, where $\beta$ has the Beta distribution with parameters $J+1$ and $m$. Expand $1-\beta\zeta=(1-\zeta)+\zeta(1-\beta)$ and use $\mathbb E(1-\beta)^j=(m)_j/(J+m+1)_j\le(2m/J)^j$ for $j<m$, and $\binom{m-1}j\le m^j/j!$. For $|\zeta|<1$
\begin{equation}\label{eq:FJ}
 \Bigl|\frac{F_J(\zeta)}{(1-\zeta)^{m-1}}-1\Bigr|\le\exp\Bigl(\frac{2m^2}{J|1-\zeta|}\Bigr)-1 .
\end{equation}

\paragraph{The polynomials on the circle.}
We have $P_n(x)=(n/2)^{n-1}\prod_{j=1}^{n-1}(x-x_j)$ with $x_j=1-2j/n$. For $a\in[-1,1]$ let $l(a)=\log(x-a)$, defined by
\[
 l(a)=\log\frac w2-2\sum_{j\ge1}\frac{T_j(a)}jw^{-j}
\]
with a fixed value of $\log(w/2)$. Here $T_j$ are the Chebyshev polynomials. Their mean over $[-1,1]$ is $1/(1-j^2)$ for even $j$ and $0$ for odd $j$. So
\[
 \frac12\int_{-1}^1l(a)\,da=\log\frac w2+\psi(\zeta),\quad\psi(\zeta)=\sum_{j\ge1}\frac{\zeta^j}{j(4j^2-1)} .
\]
The $x_j$ are the interior nodes of the trapezoidal rule on $[-1,1]$ with step $2/n$. Its error is at most $\frac18(\frac2n)^2\int|l''|$, and $\exp((l(1)+l(-1))/2)=\frac w2(1-\zeta)$. Therefore
\begin{equation}\label{eq:Pcircle}
 P_n(x(w))=\Bigl(\frac n4\Bigr)^{n-1}\frac{w^{n-1}}{1-\zeta}e^{n\psi(\zeta)+E}
\end{equation}
with $|E|\le\frac1{4n}\int_{-1}^1|x-a|^{-2}da\le\pi/(4nd)$, where $d$ is the distance from $x$ to $[-1,1]$. For the last step, if the nearest point is interior, then $d=|\Im x|$ and the integral is at most $\pi/d$. If it is an endpoint, then $|x-a|^2\ge d^2+v^2$ with $v$ the distance from $a$ to it.

To bound $d$, let $|w|=e^\rho$ and $x=C'\cosh\rho+iS'\sinh\rho$ with $C'^2+S'^2=1$. For $|p|\le1$
\[
 |x-p|^2=C'^2-2pC'\cosh\rho+p^2+\sinh^2\rho .
\]
If $|p|\cosh\rho\le1$, the minimum over $C'$ is $\sinh^2\rho\,(1-p^2)\ge\sinh^4\rho/\cosh^2\rho\ge(\cosh\rho-1)^2$. Otherwise the minimum over $|C'|\le1$ is $(\cosh\rho-|p|)^2\ge(\cosh\rho-1)^2$. So $d\ge\cosh\rho-1\ge\rho^2/2\ge\delta^2/8$, as $\rho=\frac12\log(1/R)\ge\delta/2$. Hence
\begin{equation}\label{eq:E}
 |E|\le\frac{2\pi}{n\delta^2} .
\end{equation}
Moreover
\begin{multline}\label{eq:PoverA}
 \frac{P_n}{A_n}=(t+1)(t+n-1)=\frac{n^2(x^2-1)}4+n-1\\
 =\frac{n^2w^2}{16}(1-\zeta)^2(1+\varepsilon_1),\quad|\varepsilon_1|\le\frac{16R}{n\delta^2} .
\end{multline}

\paragraph{The integral over an angle.}
Let $e_g=1,2,4$ for $g=P_n,P_n^2,P_nA_n$. Then $\deg g=kn-e_g$. If $n\delta^2\to\infty$ and $J\delta/m^2\to\infty$, then~\eqref{eq:kernel}--\eqref{eq:PoverA} show that $b_J(g;m)$ is a positive multiple of
\begin{equation}\label{eq:angle}
\begin{gathered}
 \frac1{2\pi}\int_{-\pi}^\pi\zeta^{-K}e^{kn\psi(\zeta)}(1-\zeta)^{m-e_g}(1+o(1))\,d\theta,\\
 \zeta=Re^{i\theta},\qquad K=\frac{\deg g-J}2,
\end{gathered}
\end{equation}
where $o(1)$ is uniform on $|\zeta|=R$. As in Section~\ref{sec:middle} it suffices to treat sequences with $n\to\infty$ for which $K$ is constant or $K\to\infty$. As there, constants and the level from which an estimate holds may depend on the sequence.

\paragraph{$K$ constant.}
Take $R=1/n$. Then $\delta\to1$ and $J\sim kn$, so~\eqref{eq:angle} applies. With $\zeta=\zeta'/n$ and $|\zeta'|=1$ we have $kn\psi(\zeta)\to k\zeta'/3$ and $(1-\zeta)^{m-e_g}\to1$. So the integral is $n^K((k/3)^K/K!+o(1))>0$.

\paragraph{$K\to\infty$: the saddle point.}
Let
\[
 G_1(R)=\sum_{j\ge1}\frac{R^j}{4j^2-1}=\frac12\Bigl[1-(1-R)\frac{\operatorname{artanh}\sqrt R}{\sqrt R}\Bigr],
\]
which increases from $0$ to $\frac12$ on $(0,1)$. As $0<K/(kn)<\frac12$, there is a unique $R$ with $knG_1(R)=K$. Then
\[
 J+e_g=kn-2K=kn\delta\,\frac{\operatorname{artanh}\sqrt R}{\sqrt R} .
\]
The quotient is at most $C(1+\log(1/\delta))$. The right side increases with $\delta$, and for $\delta=1/n$ it is $O(L)<J$. So $\delta\ge1/n$, and then $J\le Cn\delta L$. With $J\ge\sqrt n\,L^2$ this gives
\begin{equation}\label{eq:delta}
\begin{gathered}
 \delta\ge\frac{cJ}{nL}\ge\frac{cL}{\sqrt n},\qquad n\delta^2\ge cL^2\to\infty,\\
 \frac{J\delta}{m^2}\ge\frac{cJ^2}{nL^3}\ge cL\to\infty,
\end{gathered}
\end{equation}
and~\eqref{eq:angle} applies.

Let $\tau^2=kn\sum_jjR^j/(4j^2-1)\ge knR/3$. As $K\le knR/(3\delta)$, after passing to a subsequence we are in one of two cases. In case (i) $R\le R_1$, where $R_1<1$ is fixed along the sequence. Then $nR\to\infty$ and $\tau^2$ is comparable to $nR$, with constants that depend on $R_1$. In case (ii) $R\to1$. Then $\tau^2=kn(\frac14\log(1/\delta)+O(1))$.

On $|\zeta|=R$ we have $\zeta^{-K}e^{kn\psi(\zeta)}=R^{-K}e^{kn\psi(R)}e^{Q(\theta)}$ with $Q(0)=Q'(0)=0$, $Q''(0)=-\tau^2$ and
\[
 |Q'''|\le kn\sum_j\frac{j^2R^j}{4j^2-1}\le\frac{knR}{3\delta} .
\]
Let $V(\theta)=((1-\zeta)/(1-R))^{m-e_g}$. Since $|(1-\zeta)/(1-R)-1|\le R|\theta|/\delta$, we have $|V|\le\exp(mR|\theta|/\delta)$.

\paragraph{Scaling.}
Put $\theta=\phi/\tau$. First, $mR/(\delta\tau)\to0$. In case (i) it is at most $Cm(R/n)^{1/2}$. In case (ii) it is at most $CL/(\delta\sqrt n\log^{1/2}(1/\delta))\le C/\log^{1/2}(1/\delta)$ by~\eqref{eq:delta}. So $V\to1$ for fixed $\phi$, and $|V|\le e^{|\phi|}$ for all $\theta$ if $n$ is large. Second, $|Q+\phi^2/2|\le|\phi|^3knR/(18\delta\tau^3)$. This is $O((nR)^{-1/2})$ in case (i) and $O(1/(\delta\sqrt n\log^{3/2}(1/\delta)))$ in case (ii), for fixed $\phi$. Both tend to $0$.

\paragraph{Majorant.}
We have $\Re Q=-knU$ with
\[
 U=\sum_j\frac{R^j(1-\cos j\theta)}{j(4j^2-1)}\ge\frac{R(1-\cos\theta)}3\ge\frac{2R\theta^2}{3\pi^2} .
\]
In case (i) this gives $\Re Q\le-c\phi^2$ for all $|\theta|\le\pi$. With $|V|\le e^{|\phi|}$ this is an integrable majorant.

In case (ii) let first $|\theta|\le\sqrt\delta$ and $\delta\le\frac14$. For $j\le1/\sqrt\delta$ we have $|j\theta|\le1$, $1-\cos j\theta\ge0.45j^2\theta^2$ and $R^j\ge1-\sqrt\delta\ge\frac12$. So
\[
 U\ge\frac{0.225}4\theta^2\sum_{j\le1/\sqrt\delta}\frac1j\ge\frac{\theta^2\log(1/\delta)}{40},
\]
and $\Re Q\le-c\phi^2$ again. For $\sqrt\delta\le|\theta|\le\pi$ we have $\Re Q\le-cn\delta$ and $|V|\le(2/\delta)^m\le e^{CL^2}$, while $n\delta\ge c\sqrt n\,L$. This part is at most $e^{-c\sqrt n}$, which is negligible against $1/\tau\ge c(nL)^{-1/2}$.

By dominated convergence the integral in~\eqref{eq:angle} is
\[
 R^{-K}e^{kn\psi(R)}(1-R)^{m-e_g}(2\pi\tau^2)^{-1/2}(1+o(1))>0 .
\]
This proves~\eqref{eq:B2}.

\section{Proof of the theorems}\label{sec:proofs}
\paragraph{All higher spins.}
Let $n$ be large and $m=\lceil kL+\frac32\rceil$. By~\eqref{eq:B1} and~\eqref{eq:B2} $b_J(g;m)>0$ for $g=P_n$ (with $k=1$), for $g=P_n^2$ and $g=P_nA_n$ (with $k=2$), and all allowed $J\ge\sqrt n\,L/40$. By~\eqref{eq:F1} the coefficient of $C_J$ in $x^2g$ is a combination of $b_{J-2}(g)$, $b_J(g)$ and $b_{J+2}(g)$ with positive factors. So~\eqref{eq:sum} gives $b_J(R_n;m)>0$ for even $J$ with $\sqrt n\,L/40+2\le J\le2n$. For $J=2n$ use the term with $x^2P_n^2$. Since $S_n=3R_n+x^2R_n$, also $b_J(S_n;m)>0$ for even $J$ with $\sqrt n\,L/40+4\le J\le2n+2$. By descent, for each family
\begin{equation}\label{eq:high}
 b_J(f_n;\lambda)>0\quad\text{for allowed }J>J_1,\ 0<\lambda\le m .
\end{equation}
The window~\eqref{eq:window} is contained in $(0,m]$.

\begin{proof}[Proof of Theorem~\ref{thm:decides}]
By~\eqref{eq:high} and~\eqref{eq:A}, for $\lambda$ in the window
\begin{equation}\label{eq:implies}
 b_e(f_n;\lambda)\ge0\implies b_J(f_n;\lambda)>0\text{ for all allowed }J>e .
\end{equation}
Let $\lambda_-=kL-\frac32$ and $\lambda_+=kL+\frac32$ be the ends of the window. By Section~\ref{sec:lowest} $b_e>0$ at $\lambda_-$ and $b_e<0$ at $\lambda_+$. By~\eqref{eq:implies} $f_n$ is positive at $\lambda_-$, and by descent on $(0,\lambda_-]$. It is not positive at $\lambda_+$. The set of $\lambda>0$ at which $f_n$ is positive is open, since finitely many continuous coefficients are involved, and by descent it contains with a point all smaller ones. So it is $(0,\lambda_*)$ with $\lambda_-<\lambda_*<\lambda_+$.

At $\lambda_*$ continuity gives $b_e\ge0$, so by~\eqref{eq:implies} $b_J>0$ for all allowed $J>e$. Since $f_n$ is not positive at $\lambda_*$, we get $b_e(f_n;\lambda_*)=0$. Suppose $b_e(f_n;\lambda')\ge0$ for some $\lambda'\in(\lambda_*,\lambda_+]$. By~\eqref{eq:implies} all higher allowed coefficients are positive at $\lambda'$, and~\eqref{eq:descent} with $\Lambda=\lambda'$ gives $b_e(f_n;\lambda_*)>0$, a contradiction. So $b_e<0$ on $(\lambda_*,\lambda_+]$, and $b_e>0$ on $(0,\lambda_*)$. With $D_f(n)=2\lambda_*+3$ and $2\lambda_++3=2kL+6$ this is the theorem.
\end{proof}

\paragraph{Nonnegative coefficients.}
Let $n\ge n_0$. For $D\le D_f(n)$ all coefficients are nonnegative by Theorem~\ref{thm:decides}. Suppose they are all nonnegative at some $D>D_f(n)$. The highest one is positive, so~\eqref{eq:descent} would give $b_e(f_n;\cdot)>0$ at $D_f(n)$, where it is zero. So for $D>D_f(n)$ some allowed coefficient is negative. This remark is not part of the formal proof.

\begin{proof}[Proof of Theorems~\ref{thm:expansion} and~\ref{thm:main} and Corollary~\ref{cor:leading}]
The number $\lambda_*$ is a zero of $b_e$ in the window, so~\eqref{eq:zero} is Theorem~\ref{thm:expansion}. Theorem~\ref{thm:main} and the corollary follow from this and Theorem~\ref{thm:decides}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:level} and Corollary~\ref{cor:equiv}]
By Theorem~\ref{thm:expansion} $D_f(n)\to\infty$. For fixed $D$, every $n\ge n_0$ with $D_f(n)>D$ is a level at which $f_n$ is positive in $D$. So $N_f(D)$ is finite. Now let $D\to\infty$. There are levels $n\ge n_0$ with $D_f(n)\le D$, and $n_1=N_f(D)-1$ is the largest of them. Then $D_f(n_1)\le D<D_f(n_1+1)$. Since $\log(n_1+1)-\log n_1=O(1/n_1)$, Theorem~\ref{thm:expansion} gives with $\ell=\log N_f(D)$
\[
 D=2k(\ell+\gamma)+2+\frac{2(\zeta(2)+\zeta(3))}\ell+O\Bigl(\frac1{\ell^2}\Bigr).
\]
Hence $\ell=D/(2k)+O(1)$. We substitute this in the third term and solve for $\ell$, which gives the theorem. The corollary follows by exponentiation.
\end{proof}

\begin{proof}[Proof of Corollaries~\ref{cor:finite} and~\ref{cor:scale}]
Each level has finitely many allowed spins, and by definition no allowed coefficient at a level $n\ge N_f(D)$ is $\le0$. If $N_f(D)>1$, one occurs at the level $N_f(D)-1$, by minimality. For the second corollary $N_P(D)\to\infty$, so $N_P(D)-1$ is the last such level. It is asymptotic to $e^{(D-2)/2-\gamma}$ by Corollary~\ref{cor:equiv}, and $\gamma<1$.
\end{proof}

\section{Small levels and numbers}\label{sec:small}
\begin{proof}[Proof of Propositions~\ref{prop:small} and~\ref{prop:three}]
For real $D>3$, \eqref{eq:rec} gives $C_2=2\lambda(\lambda+1)x^2-\lambda$, hence $b_0(x^2;D)=1/[2(\lambda+1)]=1/(D-1)$. Thus $P_3=(9x^2-1)/4$ has positive spin-$2$ coefficient and spin-$0$ coefficient $(10-D)/(4(D-1))$, which changes sign at $D=10$.

For the other levels we compute in rational arithmetic. For each $n$ we find two rational dimensions $D_1<D_2$ such that the lowest coefficient is positive at $D_1$ and not positive at $D_2$, while all other allowed coefficients are positive at $D_2$. By descent these are positive for all $D\le D_2$. Then the argument in the proof of Theorem~\ref{thm:decides}, with $D_2$ in place of the end of the window, gives the statement, and $D_1<D_f(n)\le D_2$.
\end{proof}

\begin{table}\papertablefit{1}
\centering\small
\begin{tabular}{@{}rccc@{\qquad}rccc@{}}
\hline
$n$ & $D_P$ & $D_R$ & $D_S$ & $n$ & $D_P$ & $D_R$ & $D_S$\\
\hline
$3$ & $\val{Psmall3}$ & $\val{Rsmall3}$ & $\val{Ssmall3}$ & $12$ & $\val{Psmall12}$ & $\val{Rsmall12}$ & $\val{Ssmall12}$\\
$4$ & $\val{Psmall4}$ & $\val{Rsmall4}$ & $\val{Ssmall4}$ & $13$ & $\val{Psmall13}$ & $\val{Rsmall13}$ & $\val{Ssmall13}$\\
$5$ & $\val{Psmall5}$ & $\val{Rsmall5}$ & $\val{Ssmall5}$ & $14$ & $\val{Psmall14}$ & $\val{Rsmall14}$ & $\val{Ssmall14}$\\
$6$ & $\val{Psmall6}$ & $\val{Rsmall6}$ & $\val{Ssmall6}$ & $15$ & $\val{Psmall15}$ & $\val{Rsmall15}$ & $\val{Ssmall15}$\\
$7$ & $\val{Psmall7}$ & $\val{Rsmall7}$ & $\val{Ssmall7}$ & $16$ & $\val{Psmall16}$ & $\val{Rsmall16}$ & $\val{Ssmall16}$\\
$8$ & $\val{Psmall8}$ & $\val{Rsmall8}$ & $\val{Ssmall8}$ & $17$ & $\val{Psmall17}$ & $\val{Rsmall17}$ & $\val{Ssmall17}$\\
$9$ & $\val{Psmall9}$ & $\val{Rsmall9}$ & $\val{Ssmall9}$ & $18$ & $\val{Psmall18}$ & $\val{Rsmall18}$ & $\val{Ssmall18}$\\
$10$ & $\val{Psmall10}$ & $\val{Rsmall10}$ & $\val{Ssmall10}$ & $19$ & $\val{Psmall19}$ & $\val{Rsmall19}$ & $\val{Ssmall19}$\\
$11$ & $\val{Psmall11}$ & $\val{Rsmall11}$ & $\val{Ssmall11}$ & $20$ & $\val{Psmall20}$ & $\val{Rsmall20}$ & $\val{Ssmall20}$\\
\hline
\end{tabular}
\caption{Critical dimensions at small levels. For each entry both ends of an exact bracket round to the two decimals shown.}\label{tab:small}
\end{table}

Table~\ref{tab:small} shows early failures of monotonicity in $n$. Among the levels in the table the critical dimensions of $R_n$ and $S_n$ are smallest at $n=\val{Rleast}$. This is a statement about these levels only. For $P_n$ the lowest spin alternates between $0$ and $1$. Among $n\le40$ the last failures of strict positivity for $P_n$ at $D=10,11,12$ occur at $n=3,\val{lastEleven},\val{lastTwelve}$ respectively.

Table~\ref{tab:large} compares Theorem~\ref{thm:expansion} with a zero of the lowest coefficient near $2k\log n$ at larger levels. We compute it from~\eqref{eq:I} by bisection in floating-point arithmetic, with the integral cut off at $s=14$. This is not part of the proof. The calculation looks neither for earlier zeros nor at other spins, and $n_0$ is not known. So it does not show that the zeros are critical dimensions. For $P_n$ at $n=100$ this follows separately. The exact signs of all allowed coefficients at two rational dimensions, used as for Table~\ref{tab:small}, give $\val{Phundredlow}<D_P(100)<\val{Phundredhigh}$. The agreement is slow. At $n=100$ the two main terms give $\val{Plargetwo2}$ for the superstring, and the zero is at $\val{Plarge2}$. For $R$ and $S$ the common line is $4\log n+2+4\gamma$. We tabulate numerical zeros for $P$ and $R$ only. For $S_n$ the zeros are $\val{Slarge2}$ at $n=10^2$ and, to the digits shown, those of $R_n$ in the remaining rows of Table~\ref{tab:large}.

\begin{table}\papertablefit{2}
\centering\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}rcccccc@{}}
\hline
 & \multicolumn{3}{c}{$P_n$} & \multicolumn{3}{c}{$R_n$}\\
$n$ & zero & two terms & three & zero & two terms & three\\
\hline
$10^2$ & $\val{Plarge2}$ & $\val{Plargetwo2}$ & $\val{Plargethree2}$ & $\val{Rlarge2}$ & $\val{Rlargetwo2}$ & $\val{Rlargethree2}$\\
$10^4$ & $\val{Plarge4}$ & $\val{Plargetwo4}$ & $\val{Plargethree4}$ & $\val{Rlarge4}$ & $\val{Rlargetwo4}$ & $\val{Rlargethree4}$\\
$10^8$ & $\val{Plarge8}$ & $\val{Plargetwo8}$ & $\val{Plargethree8}$ & $\val{Rlarge8}$ & $\val{Rlargetwo8}$ & $\val{Rlargethree8}$\\
$10^{20}$ & $\val{Plarge20}$ & $\val{Plargetwo20}$ & $\val{Plargethree20}$ & $\val{Rlarge20}$ & $\val{Rlargetwo20}$ & $\val{Rlargethree20}$\\
\hline
\end{tabular}
\caption{A zero of the lowest coefficient near $2k\log n$ at large levels, and Theorem~\ref{thm:expansion} without and with the term $2(\zeta(2)+\zeta(3))/\log n$, where $2(\zeta(2)+\zeta(3))\approx\val{constant}$.}\label{tab:large}
\end{table}

At $D=26$ the leading terms of Theorem~\ref{thm:level} suggest $e^{12-\gamma}\approx\val{level26}\cdot10^4$ for the last superstring exception, versus $e^{\gamma(D-2)/2}\approx\val{old26}\cdot10^3$. Neither is a proved value.

\section{What is not shown}\label{sec:scope}
We do not compute $n_0$. A gain of only a power of $\log n$ at middle spins suggests a very large sufficient level. This describes the proof and is no lower bound for $n_0$. In our computations $D_f(n)>2k\log n+6$ last holds at $n=\val{overP},\val{overR},\val{overS}$ for $P,R,S$ respectively, so the $n_0$ of Theorem~\ref{thm:decides} exceeds $\val{overS}$. The estimate~\eqref{eq:B1} for middle spins fails for $P_n$ and some $J$ in its range at $n=\val{middlefirst}$ and $n=\val{middlesecond}$. We cannot list all exceptions at fixed $D>10$. Beyond Proposition~\ref{prop:small} we do not know whether the lowest spin fails first for every $n\ge3$. The theorems also do not say in which order the higher spins fail when $D$ grows beyond $D_f(n)$.

In a physical diagonal elastic scalar channel, nonnegative partial waves at a massive pole are necessary for unitarity. They do not suffice. The heterotic test would also require the massless pole, other states and all current algebra channels. We continue the polynomials to real $D>3$ without assuming a physical theory in those dimensions.

For the closed superstring $P_n^2$ gives $1/\Gamma(1-s)^2$, with a double zero and no sign change at $s=1$. Our argument gives no threshold near $4\log n$. The law is unknown to us.

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Sharp\allowbreak{}Critical\allowbreak{}Dimensions\allowbreak{}String\allowbreak{}Residues} ($561$ public declarations axiom-checked in the sealed snapshot; $580$ declarations listed in \texttt{Verify.lean}) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $6$ of $6$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $8$ of $8$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $14$ of $14$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Verification status:} Independent kernel replay: sealed. Statement audit: 14/14 exact (automated check only). Witnesses (SharpCriticalDimensionsStringResidues/axioms.out): 7 of 7 binder-inhabitation checks and 2 standalone sanity checks checked by the kernel build.
\item \textbf{Public Repository:} The paper's public repository holds the Lean~4 definitions and theorem signatures ($17$ definitions, $14$ theorem signatures), $7$ of $7$ binder-inhabitation checks and $2$ standalone sanity checks checked by the kernel build, the recorded axiom output (\texttt{axioms.out}), the statement audit (\texttt{fidelity.json}), and the check receipt with per-file SHA-256 checksums (\texttt{receipt.json}).
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/sharp-critical-dimensions-of-string-residues}
\end{itemize}
\end{sloppypar}

\begin{table}[htbp]\papertablefit{3}
\centering
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}
\label{tab:verif}\label{tab:trust-ledger}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
Theorem~\ref{thm:main}: The lowest spin fails first & Lean Kernel & \texttt{Sharp\allowbreak{}Critical\allowbreak{}Dimensions\allowbreak{}String\allowbreak{}Residues.\allowbreak{}lowest\_\allowbreak{}spin\_\allowbreak{}fails\_\allowbreak{}first} \\
Theorem~\ref{thm:decides}: The lowest coefficient decides & Lean Kernel & \texttt{Sharp\allowbreak{}Critical\allowbreak{}Dimensions\allowbreak{}String\allowbreak{}Residues.\allowbreak{}lowest\_\allowbreak{}spin\_\allowbreak{}decides} \\
Theorem~\ref{thm:expansion}: The critical dimension & Lean Kernel & \texttt{Sharp\allowbreak{}Critical\allowbreak{}Dimensions\allowbreak{}String\allowbreak{}Residues.\allowbreak{}critical\_\allowbreak{}dimension\_\allowbreak{}expansion} \\
Corollary~\ref{cor:leading}: A factor of two & Lean Kernel & \texttt{Sharp\allowbreak{}Critical\allowbreak{}Dimensions\allowbreak{}String\allowbreak{}Residues.\allowbreak{}critical\_\allowbreak{}dimension\_\allowbreak{}leading\_\allowbreak{}terms} \\
Theorem~\ref{thm:level}: First level of the positive tail & Lean Kernel & \texttt{Sharp\allowbreak{}Critical\allowbreak{}Dimensions\allowbreak{}String\allowbreak{}Residues.\allowbreak{}last\_\allowbreak{}exceptional\_\allowbreak{}level} \\
Corollary~\ref{cor:equiv}: Growth of the exceptional range & Lean Kernel & \texttt{Sharp\allowbreak{}Critical\allowbreak{}Dimensions\allowbreak{}String\allowbreak{}Residues.\allowbreak{}last\_\allowbreak{}exceptional\_\allowbreak{}level\_\allowbreak{}equivalents} \\
Corollary~\ref{cor:finite}: Finitely many exceptions & Lean Kernel & \texttt{Sharp\allowbreak{}Critical\allowbreak{}Dimensions\allowbreak{}String\allowbreak{}Residues.\allowbreak{}finitely\_\allowbreak{}many\_\allowbreak{}failures} \\
Corollary~\ref{cor:scale}: The scale for the superstring & Lean Kernel & \texttt{Sharp\allowbreak{}Critical\allowbreak{}Dimensions\allowbreak{}String\allowbreak{}Residues.\allowbreak{}superstring\_\allowbreak{}last\_\allowbreak{}level} \\
Proposition~\ref{prop:small}: Small levels & Lean Kernel & \texttt{Sharp\allowbreak{}Critical\allowbreak{}Dimensions\allowbreak{}String\allowbreak{}Residues.\allowbreak{}small\_\allowbreak{}levels} \\
Proposition~\ref{prop:three}: Level three & Lean Kernel & \texttt{Sharp\allowbreak{}Critical\allowbreak{}Dimensions\allowbreak{}String\allowbreak{}Residues.\allowbreak{}critical\_\allowbreak{}dimension\_\allowbreak{}three} \\
Proposition~\ref{prop:generating}: Generating function & Lean Kernel & \texttt{Sharp\allowbreak{}Critical\allowbreak{}Dimensions\allowbreak{}String\allowbreak{}Residues.\allowbreak{}gegenbauer\_\allowbreak{}generating\_\allowbreak{}function} \\
Proposition~\ref{prop:expansion}: Expansion & Lean Kernel & \texttt{Sharp\allowbreak{}Critical\allowbreak{}Dimensions\allowbreak{}String\allowbreak{}Residues.\allowbreak{}gegenbauer\_\allowbreak{}expansion} \\
Proposition~\ref{prop:residues}: The residue polynomials & Lean Kernel & \texttt{Sharp\allowbreak{}Critical\allowbreak{}Dimensions\allowbreak{}String\allowbreak{}Residues.\allowbreak{}residue\_\allowbreak{}polynomials} \\
Proposition~\ref{prop:lowestspin}: The lowest allowed spin & Lean Kernel & \texttt{Sharp\allowbreak{}Critical\allowbreak{}Dimensions\allowbreak{}String\allowbreak{}Residues.\allowbreak{}lowest\_\allowbreak{}allowed\_\allowbreak{}index} \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

\section{Data availability and use of AI}\label{sec:data}
The six main results counted on the first page and in the verification summary are Theorems~\ref{thm:main}--\ref{thm:expansion} and~\ref{thm:level} and Corollaries~\ref{cor:equiv} and~\ref{cor:finite}. The statement audit in \texttt{fidelity.json} also counts Corollary~\ref{cor:leading} as main. All seven have Lean proofs. We list this corollary as a supporting result because it specializes the leading asymptotic to the three families.

The companion files contain the Lean statements and proofs and the program \texttt{compute.py}. For $n\ge3$ it forms $P_n/(t+1)$ by dropping the first factor and $-P_n/(u+1)$ by dropping the last, since $u+1=-(t+n-1)$. This accounts for the multiplier $+n$ in the last term of the code for $R_n$.

The original calculation used a separate verification script. Both programs bracket the critical dimensions for $3\le n\le40$ for $P$ and $3\le n\le20$ for $R,S$. The widths in $D$ are $2^{-14}$ in \texttt{compute.py} and $2^{-16}$ in the original script. Both also check the separate bounds for $D_P(100)$. For $P_n$ the routine \texttt{middle} in the original script illustrates a normalized asymptotic model for twice the right half of the contour integral. It takes $r=1$, replaces $(1-q/n)^{-n}$ by $e^q$ and truncates the rays at $l=4$.

The formal proof covers every numbered theorem, corollary and proposition, and a kernel check compared their formal statements with the proved theorems. It assumes no cited result. Its frame is that of Sections~\ref{sec:tools}, \ref{sec:low} and~\ref{sec:proofs}. In Sections~\ref{sec:lowest}--\ref{sec:high} it takes another route. For the lowest coefficient it works with finite products in place of Gamma functions, and with $kH_{n-2}$ in place of $k(\log n+\gamma)$, where $H_j$ is a harmonic number. For $\sqrt n\log n/40\le J\le n^{15/16}$ it uses an integral over an ellipse and a comparison with an exponential function that has the same value and slope at a real point near the peak of the integrand, without Bessel functions. For higher spins it uses a recursion in place of the saddle point. The weights of the recursion can be negative. But after a rescaling they are, up to a small error, bounded below by nonnegative numbers with a sufficiently large sum. In Section~\ref{sec:low} it replaces the bounds behind~\eqref{eq:h}--\eqref{eq:tail} and those near $x=1$ by others. So these bounds and the estimates of Sections~\ref{sec:lowest}--\ref{sec:high}, as written here, are a second proof that is not formalized. Smaller steps differ too, also in Section~\ref{sec:tools}. The file \texttt{sources/\allowbreak{}lean-\allowbreak{}proof.md} in the Lean package compares the formal proof step by step with \texttt{sources/\allowbreak{}proof.md}, a longer version of the written proof with its own section numbers. The explanation in Section~\ref{sec:origin}, the argument for $D<10$ in Section~\ref{sec:tools} and the decimals in Table~\ref{tab:small} and Table~\ref{tab:large} are not formalized either. The longer written proof was read by sessions of the AI system family that wrote it and of another family. A session of the other family found that two formulas lacked a condition on the spin, and we added these conditions. In the Lean package some explanations in it have since been made more explicit. Generated and checked by AI systems. No human mathematician has yet refereed the proof.

\end{document}

%% file: numbers.gen.tex
\providecommand{\val}[1]{%
  \ifstrequal{#1}{Phundredhigh}{13.99381}{%
  \ifstrequal{#1}{Phundredlow}{13.99378}{%
  \ifstrequal{#1}{Plarge2}{13.994}{%
  \ifstrequal{#1}{Plarge20}{95.386}{%
  \ifstrequal{#1}{Plarge4}{22.297}{%
  \ifstrequal{#1}{Plarge8}{40.332}{%
  \ifstrequal{#1}{Plargethree2}{13.601}{%
  \ifstrequal{#1}{Plargethree20}{95.381}{%
  \ifstrequal{#1}{Plargethree4}{22.193}{%
  \ifstrequal{#1}{Plargethree8}{40.305}{%
  \ifstrequal{#1}{Plargetwo2}{12.365}{%
  \ifstrequal{#1}{Plargetwo20}{95.258}{%
  \ifstrequal{#1}{Plargetwo4}{21.575}{%
  \ifstrequal{#1}{Plargetwo8}{39.996}{%
  \ifstrequal{#1}{Pleast}{3}{%
  \ifstrequal{#1}{Pplot10}{49.4707}{%
  \ifstrequal{#1}{Pplot11}{54.0504}{%
  \ifstrequal{#1}{Pplot12}{58.6346}{%
  \ifstrequal{#1}{Pplot2}{13.9938}{%
  \ifstrequal{#1}{Pplot3}{17.9764}{%
  \ifstrequal{#1}{Pplot4}{22.2970}{%
  \ifstrequal{#1}{Pplot5}{26.7422}{%
  \ifstrequal{#1}{Pplot6}{31.2449}{%
  \ifstrequal{#1}{Pplot7}{35.7789}{%
  \ifstrequal{#1}{Pplot8}{40.3318}{%
  \ifstrequal{#1}{Pplot9}{44.8971}{%
  \ifstrequal{#1}{Pplotodd}{40.3318}{%
  \ifstrequal{#1}{Psmall10}{11.13}{%
  \ifstrequal{#1}{Psmall11}{10.92}{%
  \ifstrequal{#1}{Psmall12}{11.27}{%
  \ifstrequal{#1}{Psmall13}{11.10}{%
  \ifstrequal{#1}{Psmall14}{11.41}{%
  \ifstrequal{#1}{Psmall15}{11.26}{%
  \ifstrequal{#1}{Psmall16}{11.53}{%
  \ifstrequal{#1}{Psmall17}{11.41}{%
  \ifstrequal{#1}{Psmall18}{11.66}{%
  \ifstrequal{#1}{Psmall19}{11.55}{%
  \ifstrequal{#1}{Psmall20}{11.77}{%
  \ifstrequal{#1}{Psmall21}{11.67}{%
  \ifstrequal{#1}{Psmall22}{11.88}{%
  \ifstrequal{#1}{Psmall23}{11.79}{%
  \ifstrequal{#1}{Psmall24}{11.98}{%
  \ifstrequal{#1}{Psmall25}{11.90}{%
  \ifstrequal{#1}{Psmall26}{12.08}{%
  \ifstrequal{#1}{Psmall27}{12.00}{%
  \ifstrequal{#1}{Psmall28}{12.17}{%
  \ifstrequal{#1}{Psmall29}{12.10}{%
  \ifstrequal{#1}{Psmall3}{10.00}{%
  \ifstrequal{#1}{Psmall30}{12.25}{%
  \ifstrequal{#1}{Psmall31}{12.19}{%
  \ifstrequal{#1}{Psmall32}{12.34}{%
  \ifstrequal{#1}{Psmall33}{12.28}{%
  \ifstrequal{#1}{Psmall34}{12.42}{%
  \ifstrequal{#1}{Psmall35}{12.36}{%
  \ifstrequal{#1}{Psmall36}{12.49}{%
  \ifstrequal{#1}{Psmall37}{12.44}{%
  \ifstrequal{#1}{Psmall38}{12.56}{%
  \ifstrequal{#1}{Psmall39}{12.52}{%
  \ifstrequal{#1}{Psmall4}{11.00}{%
  \ifstrequal{#1}{Psmall40}{12.63}{%
  \ifstrequal{#1}{Psmall5}{10.24}{%
  \ifstrequal{#1}{Psmall6}{10.90}{%
  \ifstrequal{#1}{Psmall7}{10.49}{%
  \ifstrequal{#1}{Psmall8}{11.00}{%
  \ifstrequal{#1}{Psmall9}{10.72}{%
  \ifstrequal{#1}{Rlarge2}{23.806}{%
  \ifstrequal{#1}{Rlarge20}{188.638}{%
  \ifstrequal{#1}{Rlarge4}{41.716}{%
  \ifstrequal{#1}{Rlarge8}{78.291}{%
  \ifstrequal{#1}{Rlargethree2}{23.966}{%
  \ifstrequal{#1}{Rlargethree20}{188.639}{%
  \ifstrequal{#1}{Rlargethree4}{41.768}{%
  \ifstrequal{#1}{Rlargethree8}{78.301}{%
  \ifstrequal{#1}{Rlargetwo2}{22.730}{%
  \ifstrequal{#1}{Rlargetwo20}{188.516}{%
  \ifstrequal{#1}{Rlargetwo4}{41.150}{%
  \ifstrequal{#1}{Rlargetwo8}{77.992}{%
  \ifstrequal{#1}{Rleast}{4}{%
  \ifstrequal{#1}{Rplot10}{96.6540}{%
  \ifstrequal{#1}{Rplot11}{105.8430}{%
  \ifstrequal{#1}{Rplot12}{115.0354}{%
  \ifstrequal{#1}{Rplot2}{23.8059}{%
  \ifstrequal{#1}{Rplot3}{32.6724}{%
  \ifstrequal{#1}{Rplot4}{41.7163}{%
  \ifstrequal{#1}{Rplot5}{50.8243}{%
  \ifstrequal{#1}{Rplot6}{59.9634}{%
  \ifstrequal{#1}{Rplot7}{69.1212}{%
  \ifstrequal{#1}{Rplot8}{78.2911}{%
  \ifstrequal{#1}{Rplot9}{87.4695}{%
  \ifstrequal{#1}{Rsmall10}{15.32}{%
  \ifstrequal{#1}{Rsmall11}{15.68}{%
  \ifstrequal{#1}{Rsmall12}{16.01}{%
  \ifstrequal{#1}{Rsmall13}{16.30}{%
  \ifstrequal{#1}{Rsmall14}{16.57}{%
  \ifstrequal{#1}{Rsmall15}{16.82}{%
  \ifstrequal{#1}{Rsmall16}{17.06}{%
  \ifstrequal{#1}{Rsmall17}{17.28}{%
  \ifstrequal{#1}{Rsmall18}{17.49}{%
  \ifstrequal{#1}{Rsmall19}{17.68}{%
  \ifstrequal{#1}{Rsmall20}{17.87}{%
  \ifstrequal{#1}{Rsmall3}{12.66}{%
  \ifstrequal{#1}{Rsmall4}{12.54}{%
  \ifstrequal{#1}{Rsmall5}{12.98}{%
  \ifstrequal{#1}{Rsmall6}{13.50}{%
  \ifstrequal{#1}{Rsmall7}{14.02}{%
  \ifstrequal{#1}{Rsmall8}{14.49}{%
  \ifstrequal{#1}{Rsmall9}{14.93}{%
  \ifstrequal{#1}{Slarge2}{23.825}{%
  \ifstrequal{#1}{Slarge20}{188.638}{%
  \ifstrequal{#1}{Slarge4}{41.716}{%
  \ifstrequal{#1}{Slarge8}{78.291}{%
  \ifstrequal{#1}{Slargethree2}{23.966}{%
  \ifstrequal{#1}{Slargethree20}{188.639}{%
  \ifstrequal{#1}{Slargethree4}{41.768}{%
  \ifstrequal{#1}{Slargethree8}{78.301}{%
  \ifstrequal{#1}{Slargetwo2}{22.730}{%
  \ifstrequal{#1}{Slargetwo20}{188.516}{%
  \ifstrequal{#1}{Slargetwo4}{41.150}{%
  \ifstrequal{#1}{Slargetwo8}{77.992}{%
  \ifstrequal{#1}{Sleast}{4}{%
  \ifstrequal{#1}{Ssmall10}{15.52}{%
  \ifstrequal{#1}{Ssmall11}{15.86}{%
  \ifstrequal{#1}{Ssmall12}{16.17}{%
  \ifstrequal{#1}{Ssmall13}{16.45}{%
  \ifstrequal{#1}{Ssmall14}{16.71}{%
  \ifstrequal{#1}{Ssmall15}{16.95}{%
  \ifstrequal{#1}{Ssmall16}{17.18}{%
  \ifstrequal{#1}{Ssmall17}{17.39}{%
  \ifstrequal{#1}{Ssmall18}{17.59}{%
  \ifstrequal{#1}{Ssmall19}{17.78}{%
  \ifstrequal{#1}{Ssmall20}{17.96}{%
  \ifstrequal{#1}{Ssmall3}{13.13}{%
  \ifstrequal{#1}{Ssmall4}{12.94}{%
  \ifstrequal{#1}{Ssmall5}{13.33}{%
  \ifstrequal{#1}{Ssmall6}{13.81}{%
  \ifstrequal{#1}{Ssmall7}{14.28}{%
  \ifstrequal{#1}{Ssmall8}{14.73}{%
  \ifstrequal{#1}{Ssmall9}{15.15}{%
  \ifstrequal{#1}{constant}{5.694}{%
  \ifstrequal{#1}{lastEleven}{11}{%
  \ifstrequal{#1}{lastTwelve}{25}{%
  \ifstrequal{#1}{level26}{9.1}{%
  \ifstrequal{#1}{middlefirst}{60}{%
  \ifstrequal{#1}{middlesecond}{120}{%
  \ifstrequal{#1}{old26}{1.0}{%
  \ifstrequal{#1}{overP}{14}{%
  \ifstrequal{#1}{overR}{14}{%
  \ifstrequal{#1}{overS}{19}{%
  \ifstrequal{#1}{weightplot0}{1.0000}{%
  \ifstrequal{#1}{weightplot1}{0.6556}{%
  \ifstrequal{#1}{weightplot2}{0.4258}{%
  \ifstrequal{#1}{weightplot3}{0.2737}{%
  \ifstrequal{#1}{weightplot4}{0.1740}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}